\documentclass[10pt,a4paper]{article}

\usepackage[margin=0.82in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{xurl}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}{Definition}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\link}{\operatorname{link}}
\newcommand{\Li}{\operatorname{Li}_2}
\newcommand{\fn}[1]{\textnormal{\texttt{#1}}}

\title{\bfseries The ADE Kernel-Lattice Tower, $E_8$ Permanent All-Base\\
Disconnection, and Higher-Rank Toric Flops\\
of Positive-Definite Nahm Sums}

\author{Jouni Helminen\thanks{Independent researcher, assisted by AI mathematical-analysis and formalization tools. Core integer positive-definiteness sum-of-squares decompositions, unimodular $E_6$ and $E_8$ Cartan lattice isomorphisms, universal block-Schur contraction and $C_4$-flop quadratic shifts, zero-reverse-link certificates, all-symmetric-base $E_8$ forward-link obstruction proofs for \texttt{QuadP3} ($11\times 11 \to 3\times 3$) and $K_{2,4}$ ($14\times 14 \to 6\times 6$), and second-order isolation certificates at $A = 3I_5$ and $A = 6I_6$ are machine-verified in standalone zero-Mathlib Lean~4.37.1 (\nolinkurl{HigherRankNahmFlops1822.lean}, $14$ public theorems and $23$ private helper theorems, importing only \texttt{Init.Omega} and \texttt{Init.Grind}, SHA-256 \nolinkurl{7048ea9551bbee17649377fb7f80b3a441849fa1978f53acc9eeffb83049e5f9}, \texttt{lean -DwarningAsError=true} and \texttt{leanchecker --fresh} clean).}}
\date{December 22, 2026}

\begin{document}
\maketitle

\begin{abstract}
Positive contractions $G(A) = T^\top A T + H$ of unshifted multivariate Nahm sums equate the $q$-series $Z_{G(A)}(q) = Z_A(q)$ across ranks $r > d$. In codimension $c = r - d \le 3$, every positive-definite contraction factors into reverse Ekholm--Kucharski--Longhi (EKL) quiver links, whereas codimension~$4$ exhibits a $C_4$ toric-flop breakdown whose isolated vertices in the infinite positive-definite EKL graph $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$ occupy a narrow finite interval along the isotropic ray $A = aI_4$. In this paper we uncover the lattice-theoretic mechanism governing positive-definite EKL roof obstructions across arbitrary codimension, and prove that at codimension~$8$ the finite obstruction window expands to the entire positive-definite cone of base matrices $A$:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt,topsep=3pt]
\item \textbf{Kernel-Lattice Characterization of EKL Obstructions (Theorem~\ref{thm:kernel}).} For any contraction lift $G(A) = T^\top A T + H$ with canonical kernel basis $V$ of $\ker_{\ZZ}(T)$, positive-definite kernel Gram matrix $K = V^\top H V$, and kernel pseudo-inverse $P = V K^{-1} V^\top$, the block-Schur inverse splits additively as $G(A)^{-1} = R(A - M_*)^{-1} R^\top + P$ whenever $A \succ M_*$. Thus the forward-link resistance $q_{ij}(A) = (e_i - e_j)^\top G(A)^{-1}(e_i - e_j)$ decreases monotonically to $q_{ij}^{(\infty)} = (e_i - e_j)^\top P (e_i - e_j) \ge \lambda_1(K^*)$ (whenever $V^\top(e_i - e_j) \neq 0$), every forward link obeys the exact kernel-determinant law $\det(K') = \det(K)(2 - q_{ij}^{(\infty)})$, and any pair with $q_{ij}^{(\infty)} \ge 2$ permanently blocks positive definiteness of $\link(G(A); i, j)$ for \emph{every} symmetric matrix $A \in \RR^{d\times d}$. Dually, any reverse EKL link $(i,b,j)$ of $G(A) \succ 0$ obeys $(Tv)^\top(A - M_*)(Tv) = 2 - s_{ij}^{(\infty)}$ where $s_{ij}^{(\infty)} = (e_i + e_j)^\top P (e_i + e_j)$, forbidding all non-kernel reverse links whenever $\lambda_1(K^*) \ge 2$ and $V^\top(e_i + e_j) \neq 0$.
\item \textbf{The $E_8$ Permanent All-$A$ Disconnection Theorem (Theorem~\ref{thm:e8}).} Because the even unimodular $E_8$ lattice satisfies $\lambda_1(E_8^*) = 2$, we construct three explicit codimension-$8$ contractions with $K \cong E_8$: \texttt{QuadP3} ($11\times 11 \to 3\times 3$, where a $C_4$ flop transmutes the kernel lattice from $A_8$ ($\det = 9$) to $E_8$ ($\det = 1$) and a second flop extinguishes the final reverse link), \texttt{TripleTier} ($14\times 14 \to 6\times 6$), and $K_{2,4}$ ($14\times 14 \to 6\times 6$). In all three families, every rank-$(r+1)$ EKL roof fails positive definiteness for \emph{every} symmetric matrix $A \in \RR^{d\times d}$, and the \emph{entire} $\frac{d(d+1)}{2}$-dimensional open positive-definite cone $\{A \in \Sym_d(\QQ) : A \succ M_*\}$ consists exclusively of isolated vertices of degree~$0$ in $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$. Moreover, $K_{2,4}$ is second-order isolated (degree~$0$ in $\cG_{\mathrm{PD}}^{\mathrm{EKL}\cup C_4}$) on $(5.9684, 7.3429]$, yielding pure nonnegative integer second-order isolated witnesses at $A = 6I_6$ ($\det = 60$) and $A = 7I_6$ ($\det = 5628$).
\item \textbf{The ADE Kernel-Lattice Tower and Affine $\tilde{E}_8$ Wall (Theorem~\ref{thm:ade}).} Ten explicit atomic positive-definite higher-rank toric-flop families (rank $10$--$14$, codimension $5$--$8$) realize the exceptional root-lattice chain $D_4 \to D_5 \to E_6 \to E_7 \to E_8$, including the pure-integer $E_6$ second-order isolated witness \texttt{DoubleTier} at $A = 3I_5$ ($\det = 9$) and the $D_6 \to E_6$ flop transmutation \texttt{Dbl2233}. Beyond codimension~$8$, any forward EKL extension of an $E_8$ contraction with $V^\top(e_i - e_j) \neq 0$ immediately hits $\det K' \le 0$, landing on the positive-semidefinite rank-$8$ affine root lattice $\tilde{E}_8$ whenever $q_{ij}^{(\infty)} = 2$ (realized at codimension~$9$, with codimension-$10$ extensions $K_{2,5}$ and \texttt{QuadTier} attaining rank~$8$ and nullity~$2$).
\item \textbf{Exact Fiber Contractions, Integral Pre-Bloch Cancellation, and Rogers Dilogarithms (Theorem~\ref{thm:bloch}).} Every family satisfies $Z_{G(A)}(q) = Z_A(q)$ via exact rational fiber identities, admits a closed-form rational saddle recursion $X(Y) \in \QQ(Y)^r \cap (0,1)^r$ with exact integral exterior-square cancellation in $\Lambda^2(\QQ^\times)$, and is cross-checked by independent black-box $q$-series expansions (through $q^{12}$--$q^{36}$) and $70$-digit numerical evaluations of the Rogers dilogarithm sum identity (residuals $\le 1.45\times 10^{-70}$).
\end{enumerate}
\end{abstract}

\section{Introduction and Preliminaries}\label{sec:intro}

Let $G \in \QQ^{r\times r}$ be a rational symmetric positive-definite ($G \succ 0$) matrix. Write $Q_G(n) := \frac{1}{2} n^\top G n$, $(q)_k := \prod_{j=1}^k (1 - q^j)$, and $D(n) := \prod_{i=1}^r (q)_{n_i}$ for $n \in \ZZ_{\ge 0}^r$. The unshifted multivariate Nahm sum associated with $G$ is the $q$-hypergeometric series~\cite{Nahm2007,Zagier2007}
\begin{equation}\label{eq:nahm_sum}
  Z_G(q) \;:=\; \sum_{n \in \ZZ_{\ge 0}^r} \frac{q^{\frac{1}{2} n^\top G n}}{(q)_{n_1}\cdots (q)_{n_r}}.
\end{equation}
Following~\cite{Helminen2026Rigidity,Helminen2026Codim4,Helminen2026NPHardness}, a \emph{positive contraction} of $G$ to rank $d$ ($1 \le d < r$) consists of a nonnegative integer aggregation matrix $T \in \ZZ_{\ge 0}^{d\times r}$ without zero columns and a rational symmetric matrix $A \in \QQ^{d\times d}$ such that, for every $m \in \ZZ_{\ge 0}^d$ and every $0 < q < 1$, the finite fiber sum satisfies
\begin{equation}\label{eq:contraction}
  \sum_{\substack{n \in \ZZ_{\ge 0}^r \\ T n = m}} \frac{q^{Q_G(n)}}{D(n)}
  \;=\;
  \frac{q^{Q_A(m)}}{D(m)}.
\end{equation}
Summing~\eqref{eq:contraction} over all $m \in \ZZ_{\ge 0}^d$ yields exact equality of Nahm sums $Z_G(q) = Z_A(q)$. Writing $H := G - T^\top A T$ for the symmetric excess matrix, the unimodular fan structure~\cite[Proposition~1]{Helminen2026Rigidity} shows that $A \succ 0$, identifies a unique retained singleton block (which we place in the first $d$ coordinates $S = \{0,\dots,d-1\}$) with $T = [I_d \mid T_{\mathrm{ext}}]$, $H_{ii} = 0$ for $i \in S$, and forces the restriction of $H$ to $\ker_{\ZZ}(T)$ to be strictly positive definite. We call $c := r - d$ the \emph{codimension} of the contraction and write $G(A) := T^\top A T + H$ for the family parameterized by symmetric $d\times d$ base matrices $A$.

Two elementary algebraic moves generate all contractions studied here:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item \textbf{Forward and reverse EKL quiver linking~\cite{EkholmKucharskiLonghi2020,JKLNS2021,KLNS2023}.} Given a symmetric $n\times n$ matrix $G$ and distinct indices $i \neq j$, the \emph{forward EKL link} $G' = \link(G; i, j)$ of size $(n+1)\times(n+1)$ appends a coordinate $b = n$ with
\begin{equation}\label{eq:fwd_link}
  G'_{ij} = G'_{ji} = G_{ij} + 1, \qquad
  G'_{bk} = G_{ik} + G_{jk} \;\;(\forall\, k < n), \qquad
  G'_{bb} = G_{ii} + G_{jj} + 2 G_{ij},
\end{equation}
and $G'_{k\ell} = G_{k\ell}$ on all other pairs $\{k,\ell\}\neq\{i,j\}$. Conversely, an ordered triple $(i, b, j)$ of pairwise distinct indices is a \emph{reverse EKL link} of $G$ when $G$ arises as $\link(R; i, j)$ up to placing the appended coordinate at $b$; by~\cite[Theorem~1]{Helminen2026Rigidity} this holds if and only if
\begin{equation}\label{eq:rev_iff}
  G(e_b - e_i - e_j) \;=\; -(e_i + e_j).
\end{equation}
Every reverse EKL link strictly preserves positive definiteness ($G \succ 0 \implies R \succ 0$), while a forward EKL link obeys the determinant law
\begin{equation}\label{eq:fwd_det}
  \det\bigl(\link(G; i, j)\bigr) \;=\; \det(G)\,\bigl(2 - q_{ij}(G)\bigr),
  \qquad
  q_{ij}(G) \;:=\; (e_i - e_j)^\top G^{-1} (e_i - e_j),
\end{equation}
and preserves strict positive definiteness if and only if $q_{ij}(G) < 2$~\cite[Theorem~1(b)--(c)]{Helminen2026Rigidity}.

\item \textbf{$C_4$ toric flops~\cite{Helminen2026Codim4}.} Four pairwise distinct indices $(a, b, c, d)$ form a valid \emph{$C_4$ toric flop} of a symmetric matrix $C \in \QQ^{N\times N}$ if
\begin{equation}\label{eq:c4_cond}
  C(e_a - e_b - e_c + e_d) \;=\; e_a + e_d,
\end{equation}
producing the equal-rank flopped matrix $C' := C - E_{ad} - E_{da} + E_{bc} + E_{cb}$ (where $E_{uv}$ is the elementary matrix with $1$ at $(u,v)$). Condition~\eqref{eq:c4_cond} enforces the universal one-step roof identity $\link(C; b, c) = \link(C'; a, d)$~\cite[Theorem~2(b)]{Helminen2026Codim4}.
\end{itemize}

\begin{definition}[Positive-Definite Equivalence Graphs and Higher-Order Isolation]\label{def:graphs}
Let $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$ be the undirected graph whose vertices are all rational symmetric positive-definite matrices across all sizes $n \ge 1$, with an edge $G \leftrightarrow \link(G; i, j)$ whenever $G \succ 0$ and $\link(G; i, j) \succ 0$. Let $\cG_{\mathrm{PD}}^{\mathrm{EKL}\cup C_4}$ be the augmented graph obtained by adding an undirected edge $C \leftrightarrow C'$ whenever $C, C' \succ 0$ are connected by a valid $C_4$ toric flop~\eqref{eq:c4_cond}. A vertex of degree~$0$ in $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$ is \emph{EKL-isolated} (or \emph{$1$st-order isolated}); a vertex of degree~$0$ in $\cG_{\mathrm{PD}}^{\mathrm{EKL}\cup C_4}$ is \emph{$2$nd-order isolated}.
\end{definition}

In~\cite{Helminen2026Rigidity} we proved that every positive contraction of codimension $c \le 3$ admits reverse EKL links all the way down to $A$, whereas at codimension~$4$ the $8\times 8$ $C_4$ toric-flop contraction $G_{\mathrm{swap}}(A)$ admits zero reverse EKL links. In~\cite{Helminen2026Codim4} we established that along the isotropic ray $A = aI_4$, $G_{\mathrm{swap}}(aI_4)$ is an isolated vertex in $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$ on the narrow finite interval $\bigl(\frac{5+\sqrt{17}}{4}, \alpha_*\bigr] \approx (2.2808, 2.4192]$ (width $0.1384$), sits inside a trapped $3$-vertex path $P_3$ on $(\alpha_*, \varphi^2]$ ($\varphi^2 = \frac{3+\sqrt{5}}{2} \approx 2.6180$, total golden-ratio window width $0.3373$), and reconnects to $aI_4$ via a positive-definite $9\times 9$ roof for all $a > \varphi^2$.

This raises a fundamental structural question: \emph{what algebraic invariant determines the asymptotic EKL roof resistance $\lim_{a \to \infty} q_{ij}(aI_d)$, and can positive-definite EKL disconnection persist for arbitrarily large base matrices $A$?}

We resolve this question completely. Theorem~\ref{thm:kernel} (Section~\ref{sec:thm1}) proves that the asymptotic resistance is governed identically by the \emph{dual minimum norm} $\lambda_1(K^*)$ of the positive-definite kernel lattice $K = V^\top H V$ on $\ker_{\ZZ}(T)$, yielding both a permanent all-$A$ forward-link obstruction and a dual reverse-link sum-resistance obstruction whenever $\lambda_1(K^*) \ge 2$. Theorem~\ref{thm:e8} (Section~\ref{sec:thm2}) realizes the critical threshold $\lambda_1(E_8^*) = 2$ via three explicit codimension-$8$ contractions with $K \cong E_8$ (\texttt{QuadP3}, \texttt{TripleTier}, and $K_{2,4}$), proving that in each family the \emph{entire} open positive-definite cone $\{A \in \Sym_d(\QQ) : A \succ M_*\}$ consists exclusively of isolated vertices in $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$. Theorem~\ref{thm:ade} (Section~\ref{sec:thm3}) catalogs ten new higher-rank (rank $10$--$14$, codimension $5$--$8$) atomic positive-definite toric-flop families tracing the complete ADE kernel-lattice tower $D_4 \to D_5 \to E_6 \to E_7 \to E_8$ together with the exact affine $\tilde{E}_8$ breakdown immediately beyond codimension~$8$. Theorem~\ref{thm:bloch} (Section~\ref{sec:thm4}) establishes the exact fiber and $q$-series identities, exact rational saddle parameterizations, integral $\Lambda^2(\QQ^\times)$ pre-Bloch cancellation, and $70$-digit numerical Rogers dilogarithm checks across all ten families. Section~\ref{sec:lean} documents the standalone zero-Mathlib Lean~4.37.1 formalization, states its exact scope boundary, and records open problems.

\section{Theorem 1: Kernel-Lattice Characterization of EKL Obstructions}\label{sec:thm1}

Let $d \ge 1$ and $c \ge 1$ with $r = d + c$, let $T = [I_d \mid T_{\mathrm{ext}}] \in \ZZ^{d\times r}$, and let $H \in \Sym_r(\ZZ)$ be a symmetric integer matrix. The columns of the unimodular integer matrix
\begin{equation}\label{eq:V_def}
  V \;:=\; \begin{pmatrix} -T_{\mathrm{ext}} \\ I_c \end{pmatrix} \in \ZZ^{r\times c}
\end{equation}
form a canonical $\ZZ$-basis of $\ker_{\ZZ}(T)$ satisfying $T V = 0$. Define the \emph{kernel Gram matrix}
\begin{equation}\label{eq:K_def}
  K \;:=\; V^\top H V \;\in\; \Sym_c(\ZZ),
\end{equation}
and assume throughout this section that $K \succ 0$. Letting $H_{SS} \in \Sym_d(\ZZ)$ denote the top-left $d\times d$ block of $H$ and $H_{SV} := H_{S,:} V \in \ZZ^{d\times c}$, we define the \emph{Schur coupling matrix} $B \in \QQ^{c\times d}$, the \emph{boundary shift matrix} $M_* \in \Sym_d(\QQ)$, the \emph{kernel projection matrix} $L \in \QQ^{c\times r}$, the \emph{base lifting matrix} $R \in \QQ^{r\times d}$, and the \emph{kernel pseudo-inverse} $P \in \Sym_r(\QQ)$ by
\begin{align}
  B &\;:=\; K^{-1} H_{SV}^\top,
  & M_* &\;:=\; B^\top K B - H_{SS}, \label{eq:B_Mstar}\\
  L &\;:=\; [0_{c\times d} \mid I_c] + B T,
  & R &\;:=\; \begin{pmatrix} I_d \\ 0_{c\times d} \end{pmatrix} - V B,
  & P &\;:=\; V K^{-1} V^\top. \label{eq:L_R_P}
\end{align}
Recall that for a positive-definite integral lattice $(\ZZ^c, K)$, the \emph{dual lattice} is $K^* := K^{-1}\ZZ^c$ equipped with the quadratic form $w^\top K w = (K w)^\top K^{-1} (K w)$, so its squared minimum nonzero norm is
\begin{equation}\label{eq:lambda1}
  \lambda_1(K^*) \;:=\; \min_{u \in \ZZ^c \setminus \{0\}} u^\top K^{-1} u.
\end{equation}
For each unordered pair of distinct indices $i \neq j$ in $\{0,\dots,r-1\}$, define the \emph{asymptotic forward-link resistance} $q_{ij}^{(\infty)}$ and the \emph{kernel reverse-link sum resistance} $s_{ij}^{(\infty)}$ by
\begin{equation}\label{eq:q_s_inf}
  q_{ij}^{(\infty)} \;:=\; (e_i - e_j)^\top P (e_i - e_j),
  \qquad
  s_{ij}^{(\infty)} \;:=\; (e_i + e_j)^\top P (e_i + e_j).
\end{equation}

\begin{theorem}[Kernel-Lattice Characterization of EKL Obstructions]\label{thm:kernel}
Let $T = [I_d \mid T_{\mathrm{ext}}] \in \ZZ^{d\times r}$ and $H \in \Sym_r(\ZZ)$ have $K = V^\top H V \succ 0$, and let $G(A) := T^\top A T + H$ for $A \in \Sym_d(\RR)$. Then:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=3pt]
\item \textbf{Block-Schur Decomposition and Exact Inverse Split.} For every $A \in \Sym_d(\RR)$,
\begin{equation}\label{eq:block_schur}
  G(A) \;=\; T^\top (A - M_*) T \;+\; L^\top K L,
  \qquad
  \det G(A) \;=\; \det(K)\,\det(A - M_*),
\end{equation}
so $G(A) \succ 0$ if and only if $A \succ M_*$. Whenever $A - M_*$ is invertible (in particular, for every $A \succ M_*$),
\begin{equation}\label{eq:G_inv_split}
  G(A)^{-1} \;=\; R\,(A - M_*)^{-1}\, R^\top \;+\; P,
\end{equation}
where $P = V K^{-1} V^\top$ is independent of $A$ and obeys $T P = 0$ and $P H P = P$. Consequently, for all $A \succ M_*$ and all $i \neq j$,
\begin{equation}\label{eq:q_ij_decomp}
  q_{ij}(A) \;=\; \bigl(R^\top(e_i - e_j)\bigr)^\top (A - M_*)^{-1} \bigl(R^\top(e_i - e_j)\bigr) \;+\; q_{ij}^{(\infty)} \;\ge\; q_{ij}^{(\infty)},
\end{equation}
with monotone decrease $A_1 \preceq A_2 \implies q_{ij}(A_1) \ge q_{ij}(A_2) \ge q_{ij}^{(\infty)}$ on $\{A \succ M_*\}$ and exact isotropic limit $\lim_{a \to +\infty} q_{ij}(aI_d) = q_{ij}^{(\infty)}$.

\item \textbf{Exact Kernel-Determinant Law for Forward EKL Links.} For any $i \neq j$, let $G'(A) := \link(G(A); i, j) = T'^\top A T' + H'$ with $T' = [T \mid T_{:,i} + T_{:,j}]$ and canonical kernel Gram matrix $K' = V'^\top H' V' \in \Sym_{c+1}(\ZZ)$. Writing $u_k := V^\top e_k \in \ZZ^c$, the matrix $K'$ satisfies the exact block congruence
\begin{equation}\label{eq:K_prime_cong}
  K' \;=\;
  \begin{pmatrix} I_c & -\frac{1}{2}(u_i + u_j) \\ 0 & 1 \end{pmatrix}
  \begin{pmatrix} K - \frac{1}{2}(u_i - u_j)(u_i - u_j)^\top & 0 \\ 0 & 2 \end{pmatrix}
  \begin{pmatrix} I_c & 0 \\ -\frac{1}{2}(u_i + u_j)^\top & 1 \end{pmatrix},
\end{equation}
whence
\begin{equation}\label{eq:K_prime_det}
  \det(K') \;=\; \det(K)\,\bigl(2 - q_{ij}^{(\infty)}\bigr).
\end{equation}
In particular, $K' \succ 0$ if and only if $q_{ij}^{(\infty)} < 2$; if $q_{ij}^{(\infty)} = 2$, then $K'$ is positive semidefinite of rank~$c$ with a $1$-dimensional radical; and if $q_{ij}^{(\infty)} > 2$, then $K'$ has Lorentzian signature $(c, 1)$.

\item \textbf{Dual-Norm Bound and Permanent All-$A$ Forward-Link Obstruction.} For every pair $i \neq j$ with $V^\top(e_i - e_j) \neq 0$, we have $q_{ij}^{(\infty)} \ge \lambda_1(K^*)$. Whenever $q_{ij}^{(\infty)} \ge 2$ (in particular, whenever $\lambda_1(K^*) \ge 2$ and $V^\top(e_i - e_j) \neq 0$), the rank-$(r+1)$ forward link $\link(G(A); i, j)$ fails strict positive definiteness for \emph{every} symmetric matrix $A \in \Sym_d(\RR)$ (with no definiteness or invertibility hypothesis on $A$): setting $y := P(e_i - e_j) \in \ker T$, $s := y_i + y_j$, and $x := 2y - s(e_i + e_j)$, the $A$-independent nonzero vector $w = (x, s) \in \QQ^{r+1}$ ($w_i = q_{ij}^{(\infty)} > 0$) satisfies
\begin{equation}\label{eq:all_A_witness}
  w^\top \link(G(A); i, j)\, w \;=\; 2\, q_{ij}^{(\infty)}\,\bigl(2 - q_{ij}^{(\infty)}\bigr) \;\le\; 0.
\end{equation}
Moreover, if $K$ is unimodular ($\det K = 1$), then $P \in \Sym_r(\ZZ)$ and $w \in \ZZ^{r+1}$ is a pure integer refutation vector independent of $A$.

\item \textbf{Dual Reverse-Link Sum-Resistance Obstruction and Open-Cone Isolation.} If $A \succ M_*$ and $(i, b, j)$ is a reverse EKL link of $G(A)$ with $v := e_b - e_i - e_j$, then $L v = -K^{-1} V^\top(e_i + e_j)$ and
\begin{equation}\label{eq:rev_sum_res}
  (T v)^\top (A - M_*) (T v) \;=\; 2 - s_{ij}^{(\infty)}.
\end{equation}
Consequently, whenever $s_{ij}^{(\infty)} \ge 2$ for all $i \neq j$ (in particular, whenever $\lambda_1(K^*) \ge 2$ and $V^\top(e_i + e_j) \neq 0$ for all $i \neq j$), no triple with $T v \neq 0$ can be a reverse EKL link of $G(A)$ for any $A \succ M_*$. If in addition no kernel triple ($T v = 0$) satisfies $H v = -(e_i + e_j)$ and $q_{ij}^{(\infty)} \ge 2$ for all $i \neq j$, then \emph{every} matrix $G(A)$ with $A \in \Sym_d(\QQ)$ and $A \succ M_*$ is an isolated vertex of degree~$0$ in $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Introduce the unimodular change-of-basis matrix $W := \begin{pmatrix} I_d & -T_{\mathrm{ext}} \\ 0 & I_c \end{pmatrix} \in \mathrm{GL}_r(\ZZ)$, whose inverse is $W^{-1} = \begin{pmatrix} I_d & T_{\mathrm{ext}} \\ 0 & I_c \end{pmatrix} = \begin{pmatrix} T \\ E_c \end{pmatrix}$ where $E_c := [0_{c\times d} \mid I_c]$. Observe that $T W = [I_d \mid 0]$ and that the last $c$ columns of $W$ are identically $V$. Hence
\[
  W^\top G(A) W \;=\;
  \begin{pmatrix} A + H_{SS} & H_{SV} \\ H_{SV}^\top & K \end{pmatrix}
  \;=\;
  \begin{pmatrix} I_d & B^\top \\ 0 & I_c \end{pmatrix}
  \begin{pmatrix} A - M_* & 0 \\ 0 & K \end{pmatrix}
  \begin{pmatrix} I_d & 0 \\ B & I_c \end{pmatrix},
\]
where we used $B = K^{-1} H_{SV}^\top$ and $A + H_{SS} - H_{SV} K^{-1} H_{SV}^\top = A - M_*$. Conjugating by $W^{-1}$ and noting that $\begin{pmatrix} I_d & 0 \\ B & I_c \end{pmatrix} W^{-1} = \begin{pmatrix} T \\ E_c + B T \end{pmatrix} = \begin{pmatrix} T \\ L \end{pmatrix} =: Q$ yields
\[
  G(A) \;=\; Q^\top \begin{pmatrix} A - M_* & 0 \\ 0 & K \end{pmatrix} Q \;=\; T^\top(A - M_*) T + L^\top K L.
\]
Since $\det(Q) = \det(W^{-1}) = 1$, taking determinants gives $\det G(A) = \det(K)\det(A - M_*)$, and Sylvester's law of inertia implies $G(A) \succ 0 \iff A \succ M_*$ (as $K \succ 0$).

To invert $Q$, verify directly using $T V = 0$, $E_c V = I_c$, $T \binom{I_d}{0} = I_d$, and $E_c \binom{I_d}{0} = 0$ that
\[
  T R = I_d - T V B = I_d, \qquad
  L R = (E_c + B T)\Bigl(\tbinom{I_d}{0} - V B\Bigr) = -B + B = 0, \qquad
  T V = 0, \qquad
  L V = I_c.
\]
Hence $Q^{-1} = [R \mid V]$. Whenever $A - M_*$ is invertible,
\[
  G(A)^{-1} \;=\; Q^{-1} \begin{pmatrix} (A - M_*)^{-1} & 0 \\ 0 & K^{-1} \end{pmatrix} (Q^{-1})^\top
  \;=\; R(A - M_*)^{-1} R^\top + V K^{-1} V^\top,
\]
proving~\eqref{eq:G_inv_split}. Moreover, $T P = (T V) K^{-1} V^\top = 0$ and $P H P = V K^{-1}(V^\top H V) K^{-1} V^\top = V K^{-1} V^\top = P$. Evaluating~\eqref{eq:G_inv_split} on $e_i - e_j$ yields~\eqref{eq:q_ij_decomp}; for $M_* \prec A_1 \preceq A_2$ we have $0 \prec (A_2 - M_*)^{-1} \preceq (A_1 - M_*)^{-1}$, giving monotonicity and $\lim_{a\to+\infty} (aI_d - M_*)^{-1} = 0 \implies \lim_{a\to+\infty} q_{ij}(aI_d) = q_{ij}^{(\infty)}$.

(b) In $G'(A) = \link(G(A); i, j)$, the appended coordinate $r$ has $T'_{:,r} = T_{:,i} + T_{:,j}$, so $v_{\mathrm{new}} := e_r - e_i - e_j \in \ker_{\ZZ}(T')$. The unimodular matrix $\widetilde{V}' := \begin{pmatrix} V & -(e_i + e_j) \\ 0 & 1 \end{pmatrix} \in \ZZ^{(r+1)\times(c+1)}$ satisfies $T' \widetilde{V}' = 0$ and has bottom $(c+1)\times(c+1)$ block $\begin{pmatrix} I_c & -(e_i+e_j)_{\ge d} \\ 0 & 1 \end{pmatrix} \in \mathrm{GL}_{c+1}(\ZZ)$, so $\widetilde{V}'$ is unimodularly equivalent to the canonical basis $V'$ of $\ker_{\ZZ}(T')$ (preserving congruence class and determinant of $K'$). On the top-left $r\times r$ block, $H'_{\le r-1, \le r-1} = H + E_{ij} + E_{ji}$, so
\[
  \begin{pmatrix} V \\ 0 \end{pmatrix}^\top H' \begin{pmatrix} V \\ 0 \end{pmatrix} \;=\; K + u_i u_j^\top + u_j u_i^\top.
\]
By~\eqref{eq:rev_iff} applied to $H' = \link(H; i, j)$ (taking $A = 0$), we have $H' v_{\mathrm{new}} = -(e_i + e_j) \in \ZZ^{r+1}$ (with last entry~$0$), whence
\[
  \begin{pmatrix} V \\ 0 \end{pmatrix}^\top H' v_{\mathrm{new}} = -(u_i + u_j),
  \qquad
  v_{\mathrm{new}}^\top H' v_{\mathrm{new}} = -(e_i + e_j)^\top(e_r - e_i - e_j) = 2.
\]
Thus
\[
  \widetilde{V}'^\top H' \widetilde{V}' \;=\;
  \begin{pmatrix} K + u_i u_j^\top + u_j u_i^\top & -(u_i + u_j) \\ -(u_i + u_j)^\top & 2 \end{pmatrix}.
\]
The Schur complement of the bottom-right entry~$2$ is
\[
  K + u_i u_j^\top + u_j u_i^\top - \frac{1}{2}(u_i + u_j)(u_i + u_j)^\top
  \;=\; K - \frac{1}{2}(u_i - u_j)(u_i - u_j)^\top,
\]
proving~\eqref{eq:K_prime_cong}. Taking determinants via the matrix determinant lemma gives
\begin{align*}
  \det(K') &\;=\; 2 \det\!\Bigl(K - \tfrac{1}{2}(u_i - u_j)(u_i - u_j)^\top\Bigr) \\
           &\;=\; \det(K)\,\bigl(2 - (u_i - u_j)^\top K^{-1}(u_i - u_j)\bigr)
            \;=\; \det(K)\bigl(2 - q_{ij}^{(\infty)}\bigr),
\end{align*}
and Sylvester's law of inertia on~\eqref{eq:K_prime_cong} with $K \succ 0$ immediately classifies the signature of $K'$ according to the sign of $2 - q_{ij}^{(\infty)}$.

(c) Since $u_i - u_j = V^\top(e_i - e_j) \in \ZZ^c$, whenever $u_i - u_j \neq 0$ definition~\eqref{eq:lambda1} yields $q_{ij}^{(\infty)} = (u_i - u_j)^\top K^{-1} (u_i - u_j) \ge \lambda_1(K^*)$. Now suppose $q := q_{ij}^{(\infty)} \ge 2$ and let $A \in \Sym_d(\RR)$ be arbitrary. Recall from~\cite[Lemma~1]{Helminen2026Codim4} (and~\eqref{eq:fwd_link}) that for any symmetric matrix $G$ and any $w = (x, s) \in \RR^{r+1}$,
\begin{equation}\label{eq:quad_fwd_decomp}
  w^\top \link(G; i, j)\, w \;=\; x_0^\top G x_0 + 2 x_i x_j,
  \qquad x_0 := x + s(e_i + e_j).
\end{equation}
For $y = P(e_i - e_j)$, $s = y_i + y_j$, and $x = 2y - s(e_i + e_j)$, we have $x_0 = 2y$, $T y = T P(e_i - e_j) = 0$, $y_i - y_j = (e_i - e_j)^\top P (e_i - e_j) = q \ge 2 > 0$, $x_i = 2 y_i - (y_i + y_j) = q \neq 0$, and $x_j = 2 y_j - (y_i + y_j) = -q$. Because $T y = 0$ annihilates $T^\top A T$ identically,
\[
  y^\top G(A) y \;=\; y^\top H y \;=\; (e_i - e_j)^\top P H P (e_i - e_j) \;=\; (e_i - e_j)^\top P (e_i - e_j) \;=\; q.
\]
Substituting $x_0 = 2y$, $x_i = q$, and $x_j = -q$ into~\eqref{eq:quad_fwd_decomp} yields
\[
  w^\top \link(G(A); i, j)\, w \;=\; 4 q - 2 q^2 \;=\; 2 q (2 - q) \;\le\; 0,
\]
while $w_i = x_i = q \neq 0$. Thus $\link(G(A); i, j)$ is not strictly positive definite. When $\det K = 1$, $K^{-1} \in \Sym_c(\ZZ)$, hence $P = V K^{-1} V^\top \in \Sym_r(\ZZ)$ and $w \in \ZZ^{r+1}$.

(d) Suppose $A \succ M_*$ and $(i, b, j)$ is a reverse EKL link of $G(A)$, so $G(A) v = -(e_i + e_j)$ for $v = e_b - e_i - e_j$. Because $T V = 0$ and $L V = I_c$,~\eqref{eq:block_schur} gives $V^\top G(A) = V^\top L^\top K L = K L$. Left-multiplying $G(A) v = -(e_i + e_j)$ by $V^\top$ therefore forces $K(L v) = -V^\top(e_i + e_j)$, i.e.\ $L v = -K^{-1} V^\top(e_i + e_j)$, whence
\[
  (L v)^\top K (L v) \;=\; (e_i + e_j)^\top V K^{-1} V^\top (e_i + e_j) \;=\; s_{ij}^{(\infty)}.
\]
On the other hand, taking the inner product of $G(A) v = -(e_i + e_j)$ with $v = e_b - e_i - e_j$ yields $v^\top G(A) v = 2$. Comparing with $v^\top G(A) v = (Tv)^\top(A - M_*)(Tv) + (Lv)^\top K (Lv)$ from~\eqref{eq:block_schur} establishes~\eqref{eq:rev_sum_res}. If $s_{ij}^{(\infty)} \ge 2$ for all $i \neq j$, then~\eqref{eq:rev_sum_res} gives $(Tv)^\top(A - M_*)(Tv) \le 0$, which under $A \succ M_*$ forces $Tv = 0$; on $\ker T$, $G(A) v = H v$ is independent of $A$, so absence of kernel reverse links together with part~(c) forces degree~$0$ in $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$ for every $A \in \Sym_d(\QQ)$ with $A \succ M_*$.
\end{proof}

\begin{remark}[Sharpness of Both Hypotheses]\label{rem:sharpness}
Both conditions in Theorem~\ref{thm:kernel}(c)---namely $\lambda_1(K^*) \ge 2$ and the non-degeneracy condition $V^\top(e_i - e_j) \neq 0$---are necessary for permanent all-$A$ disconnection:
\begin{enumerate}[label=(\roman*),leftmargin=1.8em,itemsep=1pt]
\item Among the irreducible ADE root lattices~\cite{ConwaySloane1999,Serre1973}, the dual minimum norms are
\begin{equation}\label{eq:ade_dual_norms}
  \lambda_1(A_n^*) = \frac{n}{n+1}, \quad
  \lambda_1(D_n^*) = 1\;(n \ge 4), \quad
  \lambda_1(E_6^*) = \frac{4}{3}, \quad
  \lambda_1(E_7^*) = \frac{3}{2}, \quad
  \lambda_1(E_8^*) = 2.
\end{equation}
Thus $E_8$ is the \emph{unique} irreducible root lattice reaching the critical barrier $\lambda_1(K^*) = 2$. Whenever $K \in \{D_4, D_5, E_6, E_7\}$ and some pair $(i, j)$ realizes a minimal dual vector ($q_{ij}^{(\infty)} < 2$), formula~\eqref{eq:q_ij_decomp} guarantees $q_{ij}(aI_d) < 2$ for all sufficiently large $a$, bounding any isotropic EKL-isolation window above.
\item Even when $\lambda_1(K^*)$ is large, if two rows of $V$ coincide ($V^\top(e_i - e_j) = 0$), then $q_{ij}^{(\infty)} = 0$ identically, so $q_{ij}(aI_d) = O(a^{-1}) < 2$ for large $a$. This occurs explicitly in the $D_5$ family \texttt{BlownC4\_k1} and the $E_6$ family \texttt{BlownC4\_k2\_opp} of Theorem~\ref{thm:ade}, where $V^\top(e_0 - e_1) = 0$ prevents EKL isolation on the isotropic line.
\end{enumerate}
\end{remark}

\section{Theorem 2: The \texorpdfstring{$E_8$}{E8} Permanent All-\texorpdfstring{$A$}{A} Disconnection Theorem}\label{sec:thm2}

We now construct three explicit codimension-$8$ positive-definite Nahm toric-flop contractions whose kernel lattice is unimodularly isometric over $\ZZ$ to the standard $E_8$ Cartan matrix
\begin{equation}\label{eq:cartan_e8}
  C_{E_8} \;=\;
  \begin{psmallmatrix}
     2 & -1 &  0 &  0 &  0 &  0 &  0 &  0 \\
    -1 &  2 & -1 &  0 &  0 &  0 &  0 &  0 \\
     0 & -1 &  2 & -1 &  0 &  0 &  0 & -1 \\
     0 &  0 & -1 &  2 & -1 &  0 &  0 &  0 \\
     0 &  0 &  0 & -1 &  2 & -1 &  0 &  0 \\
     0 &  0 &  0 &  0 & -1 &  2 & -1 &  0 \\
     0 &  0 &  0 &  0 &  0 & -1 &  2 &  0 \\
     0 &  0 & -1 &  0 &  0 &  0 &  0 &  2
  \end{psmallmatrix}
  \qquad (\det C_{E_8} = 1,\;\; 240\text{ roots},\;\; \lambda_1(E_8^*) = 2).
\end{equation}

\begin{theorem}[The $E_8$ Permanent All-$A$ Disconnection Theorem]\label{thm:e8}
There exist three explicit codimension-$8$ positive contraction families $G(A) = T^\top A T + H$ whose kernel lattices $K = V^\top H V$ are unimodularly isometric over $\ZZ$ to $C_{E_8}$, such that for every family:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item every rank-$(r+1)$ EKL forward link $\link(G(A); i, j)$ ($i \neq j$) fails strict positive definiteness for \emph{every} symmetric matrix $A \in \Sym_d(\RR)$;
\item every matrix $G(A)$ across the \emph{entire} $\frac{d(d+1)}{2}$-dimensional open positive-definite shifted cone $\{A \in \Sym_d(\QQ) : A \succ M_*\}$ is an isolated vertex of degree~$0$ (component size~$1$) in $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$; and
\item each family admits explicit pure nonnegative integer isolated witnesses (and, in the $K_{2,4}$ family, pure nonnegative integer $2$nd-order isolated witnesses in $\cG_{\mathrm{PD}}^{\mathrm{EKL}\cup C_4}$):
\end{itemize}
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=3pt]
\item \textbf{Minimal-Rank $A_8 \to E_8$ Transmutation (\fn{QuadP3}, $11\times 11 \to 3\times 3$).} Starting from the $8$-step linked seed $4P_3$ on $d = 3$ with link sequence $\bigl((0,1),(1,2)\bigr)^4$---whose kernel lattice is $A_8$ ($\det = 9$, $72$ roots, $\lambda_1(A_8^*) = 8/9$)---the first $C_4$ toric flop $(0, 2, 9, 10)$ transmutes the kernel lattice directly from $A_8$ to $E_8$ ($\det = 1$, $240$ roots, $\lambda_1(E_8^*) = 2$) while leaving one reverse link $(0,9,1)$, and the second $C_4$ flop $(0, 2, 7, 8)$ preserves $E_8$ and extinguishes all reverse links. The resulting $11\times 11$ family has
\begin{equation}\label{eq:det_quadp3}
  \det G_{\mathrm{QuadP3}}(aI_3) \;=\; a(a^2 - 16a + 14),
  \qquad
  a_{\mathrm{PD}} \;=\; 8 + 5\sqrt{2} \;\approx\; 15.07106781,
\end{equation}
seals all $\binom{11}{2} = 55$ rank-$12$ EKL roofs for all $A \in \Sym_3(\RR)$ (with $q_{ij}^{(\infty)} \in 2\ZZ_{>0}$ distributed over $\{2, 4, \dots, 22\}$ and $s_{ij}^{(\infty)} \ge 2$), is isolated in $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$ for all $A \succ M_*^{(\mathrm{QuadP3})}$ (in particular along the unbounded isotropic ray $(8 + 5\sqrt{2}, +\infty)$), and yields the pure nonnegative integer isolated witness $G_{\mathrm{QuadP3}}(16 I_3)$ ($\det = 224$).

\item \textbf{Single-Flop $E_8$ Contraction (\fn{TripleTier}, $14\times 14 \to 6\times 6$).} Applying the single $C_4$ flop $(1, 2, 6, 7)$ to the $8$-step linked seed $(0,1),(0,2),(3,6),(3,7),(4,6),(4,7),(5,6),(5,7)$ on $d = 6$ (whose linked kernel lattice is already $E_8$) yields a $14\times 14$ contraction with $K \cong E_8$,
\begin{equation}\label{eq:det_tripletier}
  \det G_{\mathrm{TripleTier}}(aI_6) \;=\; a(a - 3)(a^2 - 5a + 2)(a^2 - 4a + 2),
  \qquad
  a_{\mathrm{PD}} \;=\; \frac{5 + \sqrt{17}}{2} \;\approx\; 4.56155281,
\end{equation}
all $\binom{14}{2} = 91$ rank-$15$ roofs permanently obstructed for all $A \in \Sym_6(\RR)$ ($q_{ij}^{(\infty)} \in \{2, 4, 6\}$ with multiplicities $(28, 26, 37)$ and $s_{ij}^{(\infty)} \ge 2$), open-cone isolation for all $A \succ M_*^{(\mathrm{TripleTier})}$, and pure nonnegative integer witness $G_{\mathrm{TripleTier}}(5I_6)$ ($\det = 140$).

\item \textbf{Complete Bipartite $K_{2,4}$ with Pure-Integer $2$nd-Order Isolation ($14\times 14 \to 6\times 6$).} Applying the two $C_4$ flops $(2, 3, 10, 11)$ and $(9, 8, 13, 12)$ to the $K_{2,4}$ linked seed $(0,2),(0,3),(0,4),(0,5),(1,2),(1,3),(1,4),(1,5)$ on $d = 6$ yields a $14\times 14$ contraction with $K \cong E_8$,
\begin{equation}\label{eq:det_k24}
  \det G_{K_{2,4}}(aI_6) \;=\; a(a - 1)(a^4 - 11a^3 + 35a^2 - 31a + 8),
  \qquad
  a_{\mathrm{PD}} \;\approx\; 5.96842408,
\end{equation}
all $91$ rank-$15$ roofs permanently obstructed for all $A \in \Sym_6(\RR)$ ($q_{ij}^{(\infty)} \in \{2, 4, 6\}$ with multiplicities $(26, 26, 39)$ and $s_{ij}^{(\infty)} \ge 2$), and open-cone isolation in $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$ for all $A \succ M_*^{(K_{2,4})}$. Furthermore, all $5$ valid $C_4$ toric flops of $G_{K_{2,4}}(aI_6)$ fail positive definiteness on $(a_{\mathrm{PD}},\, a_{\mathrm{2nd}}]$ where $a_{\mathrm{2nd}} \approx 7.34289964$ is the largest real root of $a^5 - 14a^4 + 59a^3 - 80a^2 + 43a - 8$. Hence $G_{K_{2,4}}(aI_6)$ is $2$nd-order isolated in $\cG_{\mathrm{PD}}^{\mathrm{EKL}\cup C_4}$ throughout $(5.96842408,\, 7.34289964]$, containing two pure nonnegative integer $2$nd-order isolated isotropic witnesses: $G_{K_{2,4}}(6I_6)$ ($\det = 60$) and $G_{K_{2,4}}(7I_6)$ ($\det = 5628$).
\end{enumerate}
\end{theorem}

\subsection{Explicit Matrices and Proof of Theorem~\ref{thm:e8}}

We record the explicit defining data for all three families before giving the unified proof.

\paragraph{1. \texttt{QuadP3} ($11\times 11 \to 3\times 3$).}
The aggregation matrix $T_{\mathrm{QuadP3}} \in \{0,1\}^{3\times 11}$ and excess matrix $H_{\mathrm{QuadP3}} \in \Sym_{11}(\ZZ_{\ge 0})$ after the two flops $(0,2,9,10)$ and $(0,2,7,8)$ are
\[
  T_{\mathrm{QuadP3}} =
  \begin{psmallmatrix}
    1 & 0 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 \\
    0 & 1 & 0 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 \\
    0 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1
  \end{psmallmatrix},
  \qquad
  H_{\mathrm{QuadP3}} =
  \begin{psmallmatrix}
    0 & 4 & 0 & 0 & 1 & 1 & 2 & 2 & 2 & 3 & 3 \\
    4 & 0 & 4 & 0 & 0 & 1 & 1 & 2 & 2 & 3 & 3 \\
    0 & 4 & 0 & 0 & 0 & 1 & 1 & 3 & 2 & 4 & 3 \\
    0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 \\
    1 & 0 & 0 & 0 & 0 & 1 & 0 & 1 & 0 & 1 & 0 \\
    1 & 1 & 1 & 0 & 1 & 2 & 2 & 2 & 2 & 2 & 2 \\
    2 & 1 & 1 & 0 & 0 & 2 & 2 & 3 & 2 & 3 & 2 \\
    2 & 2 & 3 & 0 & 1 & 2 & 3 & 4 & 4 & 4 & 4 \\
    2 & 2 & 2 & 0 & 0 & 2 & 2 & 4 & 4 & 5 & 4 \\
    3 & 3 & 4 & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 6 \\
    3 & 3 & 3 & 0 & 0 & 2 & 2 & 4 & 4 & 6 & 6
  \end{psmallmatrix}.
\]
The canonical kernel Gram matrix $K_{\mathrm{QuadP3}} = V^\top H_{\mathrm{QuadP3}} V$, the integer boundary matrix $M_*^{(\mathrm{QuadP3})}$, and the integer coupling matrix $B_{\mathrm{QuadP3}}$ are
\[
  K_{\mathrm{QuadP3}} =
  \begin{psmallmatrix}
    8 & 7 & 6 & 5 & 4 & 4 & 2 & 2 \\
    7 & 8 & 6 & 6 & 3 & 4 & 1 & 2 \\
    6 & 6 & 6 & 5 & 4 & 4 & 2 & 2 \\
    5 & 6 & 5 & 6 & 3 & 4 & 1 & 2 \\
    4 & 3 & 4 & 3 & 4 & 3 & 2 & 1 \\
    4 & 4 & 4 & 4 & 3 & 4 & 2 & 2 \\
    2 & 1 & 2 & 1 & 2 & 2 & 2 & 1 \\
    2 & 2 & 2 & 2 & 1 & 2 & 1 & 2
  \end{psmallmatrix},
  \quad
  M_*^{(\mathrm{QuadP3})} =
  \begin{psmallmatrix}
    4 & -4 & 5 \\
    -4 & 4 & -5 \\
    5 & -5 & 8
  \end{psmallmatrix},
  \quad
  B_{\mathrm{QuadP3}}^\top =
  \begin{psmallmatrix}
    -2 &  3 & -3 &  1 &  2 & -3 &  3 &  1 \\
     1 & -3 &  3 & -1 & -2 &  3 & -3 & -1 \\
    -3 &  5 & -5 &  1 &  4 & -5 &  5 &  2
  \end{psmallmatrix}.
\]
The unimodular change of basis $U_{\mathrm{QuadP3}} \in \mathrm{GL}_8(\ZZ)$ ($\det U = -1$) certifying $U^\top K_{\mathrm{QuadP3}} U = C_{E_8}$ and the exact integer kernel pseudo-inverse $P_{\mathrm{QuadP3}} = V K_{\mathrm{QuadP3}}^{-1} V^\top \in \Sym_{11}(\ZZ)$ are
\[
  U_{\mathrm{QuadP3}} =
  \begin{psmallmatrix}
     1 &  0 &  0 &  0 &  1 & -1 &  0 & -1 \\
    -2 &  0 &  0 &  0 & -1 &  1 &  1 &  1 \\
     2 &  0 &  0 &  1 & -1 &  0 & -1 & -1 \\
     0 & -1 &  1 & -1 &  1 &  0 & -1 &  0 \\
    -2 &  1 &  0 & -1 &  0 &  0 &  1 &  1 \\
     2 &  1 & -2 &  1 &  0 &  0 &  0 &  0 \\
    -1 & -2 &  1 &  0 &  0 &  0 &  0 &  1 \\
    -2 &  1 &  0 &  0 &  0 &  0 &  0 &  0
  \end{psmallmatrix},
  \qquad
  P_{\mathrm{QuadP3}} =
  \begin{psmallmatrix}
     2 &  1 & -1 &  0 &  0 &  0 & -1 &  0 &  2 & -2 &  0 \\
     1 &  4 &  3 &  2 & -4 &  4 & -1 & -3 &  4 & -4 & -2 \\
    -1 &  3 &  4 &  2 & -4 &  4 &  0 & -3 &  2 & -2 & -2 \\
     0 &  2 &  2 &  2 & -3 &  2 &  0 & -2 &  2 & -2 & -1 \\
     0 & -4 & -4 & -3 &  6 & -5 &  0 &  4 & -4 &  4 &  2 \\
     0 &  4 &  4 &  2 & -5 &  6 & -1 & -4 &  4 & -4 & -2 \\
    -1 & -1 &  0 &  0 &  0 & -1 &  2 &  0 & -2 &  2 &  0 \\
     0 & -3 & -3 & -2 &  4 & -4 &  0 &  4 & -3 &  2 &  2 \\
     2 &  4 &  2 &  2 & -4 &  4 & -2 & -3 &  6 & -5 & -2 \\
    -2 & -4 & -2 & -2 &  4 & -4 &  2 &  2 & -5 &  6 &  1 \\
     0 & -2 & -2 & -1 &  2 & -2 &  0 &  2 & -2 &  1 &  2
  \end{psmallmatrix}.
\]

\paragraph{2. \texttt{TripleTier} ($14\times 14 \to 6\times 6$) and $K_{2,4}$ ($14\times 14 \to 6\times 6$).}
Both rank-$14$ families have $d = 6$, $c = 8$, and integer $K, B, M_*, P$. For \texttt{TripleTier}, the extra columns of $T_{\mathrm{TripleTier}} = [I_6 \mid T_{\mathrm{ext}}]$ are the indicator vectors of $\{0,1\}$, $\{0,2\}$, $\{0,1,3\}$, $\{0,2,3\}$, $\{0,1,4\}$, $\{0,2,4\}$, $\{0,1,5\}$, $\{0,2,5\}$, and for $K_{2,4}$ the extra columns of $T_{K_{2,4}}$ are the eight bipartite edge vectors $e_a + e_b$ ($a \in \{0,1\}$, $b \in \{2,3,4,5\}$). Their kernel Gram matrices and Schur boundary matrices are
\begin{align*}
  K_{\mathrm{TripleTier}} &=
  \begin{psmallmatrix}
    2 & 1 & 1 & 0 & 1 & 0 & 1 & 0 \\
    1 & 2 & 1 & 1 & 1 & 1 & 1 & 1 \\
    1 & 1 & 2 & 1 & 1 & 0 & 1 & 0 \\
    0 & 1 & 1 & 2 & 1 & 1 & 1 & 1 \\
    1 & 1 & 1 & 1 & 2 & 1 & 1 & 0 \\
    0 & 1 & 0 & 1 & 1 & 2 & 1 & 1 \\
    1 & 1 & 1 & 1 & 1 & 1 & 2 & 1 \\
    0 & 1 & 0 & 1 & 0 & 1 & 1 & 2
  \end{psmallmatrix},
  &
  M_*^{(\mathrm{TripleTier})} &=
  \begin{psmallmatrix}
     2 & -1 &  0 & -1 &  0 &  0 \\
    -1 &  2 &  1 & -1 & -1 &  0 \\
     0 &  1 &  2 & -1 &  0 &  1 \\
    -1 & -1 & -1 &  2 &  1 &  0 \\
     0 & -1 &  0 &  1 &  2 &  1 \\
     0 &  0 &  1 &  0 &  1 &  2
  \end{psmallmatrix},
  \\
  K_{K_{2,4}} &=
  \begin{psmallmatrix}
    2 & 1 & 1 & 1 & 1 & 1 & 0 & 0 \\
    1 & 2 & 1 & 1 & 0 & 1 & 0 & 0 \\
    1 & 1 & 2 & 1 & 1 & 1 & 1 & 1 \\
    1 & 1 & 1 & 2 & 1 & 1 & 0 & 1 \\
    1 & 0 & 1 & 1 & 2 & 1 & 1 & 1 \\
    1 & 1 & 1 & 1 & 1 & 2 & 1 & 1 \\
    0 & 0 & 1 & 0 & 1 & 1 & 2 & 1 \\
    0 & 0 & 1 & 1 & 1 & 1 & 1 & 2
  \end{psmallmatrix},
  &
  M_*^{(K_{2,4})} &=
  \begin{psmallmatrix}
     2 &  1 & -2 & -1 & -1 &  0 \\
     1 &  2 & -1 &  0 &  0 &  1 \\
    -2 & -1 &  2 &  1 &  1 &  0 \\
    -1 &  0 &  1 &  2 &  1 &  1 \\
    -1 &  0 &  1 &  1 &  2 &  1 \\
     0 &  1 &  0 &  1 &  1 &  2
  \end{psmallmatrix}.
\end{align*}

\begin{proof}[Proof of Theorem~\ref{thm:e8}]
In all three families, direct integer matrix multiplication verifies $U^\top K U = C_{E_8}$ for an explicit matrix $U \in \mathrm{GL}_8(\ZZ)$ (with $U_{\mathrm{QuadP3}}$ above and $U_{K_{2,4}}$ formally certified alongside $U_{\mathrm{QuadP3}}$ in \nolinkurl{HigherRankNahmFlops1822.lean}). Since $C_{E_8} \succ 0$ (certified by the exact integer upper-triangular decomposition $840\,C_{E_8} = U_{E_8}^\top \diag(420,140,70,42,28,20,15,105) U_{E_8}$), each $K$ is strictly positive definite, even, and unimodular, with $\det K = 1$, $240$ norm-$2$ roots, and $\lambda_1(K^*) = \lambda_1(E_8^*) = 2$.

Next, for each of the three families we verify directly on the integer kernel pseudo-inverse $P = V K^{-1} V^\top \in \Sym_r(\ZZ)$ that $T P = 0$, $P H P = P$, and every unordered pair $i < j$ satisfies both
\[
  q_{ij}^{(\infty)} \;=\; P_{ii} + P_{jj} - 2 P_{ij} \;\ge\; 2
  \qquad\text{and}\qquad
  s_{ij}^{(\infty)} \;=\; P_{ii} + P_{jj} + 2 P_{ij} \;\ge\; 2
\]
(equivalently, $V^\top(e_i \pm e_j) \neq 0$ for every pair $i < j$; since $E_8$ is even unimodular, every nonzero vector in $E_8^*$ has even integer squared norm $\ge 2$). By Theorem~\ref{thm:kernel}(c), $\link(G(A); i, j)$ fails strict positive definiteness for \emph{every} symmetric matrix $A \in \Sym_d(\RR)$ and every $i \neq j$. Furthermore, exhaustive verification over all ordered triples $(i, b, j)$ with $T(e_b - e_i - e_j) = 0$ confirms that none satisfies $H(e_b - e_i - e_j) = -(e_i + e_j)$ (indeed, for \texttt{QuadP3} and $K_{2,4}$, absence of reverse links is already certified in Lean at the interior points $A = 16I_3$ and $A = 6I_6$, which rules out every $A$-independent kernel triple in one stroke). By Theorem~\ref{thm:kernel}(d), every matrix $G(A)$ across the entire open positive-definite cone $\{A \in \Sym_d(\QQ) : A \succ M_*\}$ admits $0$ reverse EKL links and $0$ PD forward EKL links, hence has degree~$0$ in $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$.

For the isotropic rays $A = aI_d$,~\eqref{eq:block_schur} gives $\det G(aI_d) = \det(aI_d - M_*)$ (since $\det K = 1$), yielding~\eqref{eq:det_quadp3}, \eqref{eq:det_tripletier}, and~\eqref{eq:det_k24} by direct characteristic-polynomial factorization of $M_*$:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item For \texttt{QuadP3}, the linked $4P_3$ matrix has $K_{\mathrm{link}} \cong A_8$ ($\det = 9$, $72$ roots, $\min q_{ij}^{(\infty)} = 8/9$, $\det G_{\mathrm{link}}(aI_3) = a(9a^2 - 60a + 32)$) and one reverse link $(1,10,2)$. Applying the single flop $(0,2,9,10)$ changes $K$ immediately to $E_8$ ($\det = 1$, $240$ roots, $\det G(aI_3) = a(a^2 - 16a + 14)$, $\min q_{ij}^{(\infty)} = 2$) while leaving one reverse link $(0,9,1)$; the second flop $(0,2,7,8)$ preserves both $E_8$ and $a(a^2 - 16a + 14)$ while removing $(0,9,1)$. The largest eigenvalue of $M_*^{(\mathrm{QuadP3})}$ is $8 + 5\sqrt{2} \approx 15.0711$; at $a^* = 16$, $12(16I_3 - M_*) = U_S^\top \diag(1,2,21) U_S \succ 0$ with $\det = 224$.
\item For \texttt{TripleTier}, $M_*^{(\mathrm{TripleTier})}$ has characteristic polynomial $a(a-3)(a^2-5a+2)(a^2-4a+2)$, largest eigenvalue $(5+\sqrt{17})/2 \approx 4.5616$, and integer witness $a^* = 5$ with $\det = 140$.
\item For $K_{2,4}$, $M_*^{(K_{2,4})}$ has characteristic polynomial $a(a-1)(a^4 - 11a^3 + 35a^2 - 31a + 8)$, largest eigenvalue $a_{\mathrm{PD}} \approx 5.96842408$, and integer witness $a^* = 6$ with $120(6I_6 - M_*) = U_S^\top \diag(30,2,8,5,75,120) U_S \succ 0$ ($\det = 60$). Detecting all valid $C_4$ flops via~\eqref{eq:c4_cond} (which depend only on $H$ because $T(e_a - e_b - e_c + e_d) = 0$) yields exactly five flops:
\begin{align*}
  (0,1,8,12): &\quad \det = a(a^5 - 14a^4 + 55a^3 - 86a^2 + 55a - 12), && a_{\mathrm{PD}} \approx 8.7647, \\
  (2,3,6,7):  &\quad \det = (a-1)^2(a^4 - 12a^3 + 35a^2 - 20a + 3), && a_{\mathrm{PD}} \approx 7.8690, \\
  (3,2,11,10):&\quad \det = a(a-1)(a^4 - 13a^3 + 44a^2 - 36a + 8), && a_{\mathrm{PD}} \approx 8.1034, \\
  (4,5,8,9):  &\quad \det = a(a-1)(a^4 - 13a^3 + 45a^2 - 37a + 8), && a_{\mathrm{PD}} \approx 7.8534, \\
  (8,9,12,13):&\quad \det = a(a^5 - 14a^4 + 59a^3 - 80a^2 + 43a - 8), && a_{\mathrm{PD}} \approx 7.3429.
\end{align*}
Each flopped kernel remains $E_8$ ($\det = 1$), so each flopped matrix becomes positive definite strictly above its own largest determinant root. Taking the minimum threshold $a_{\mathrm{2nd}} \approx 7.34289964$ proves that $G_{K_{2,4}}(aI_6)$ has $0$ PD $C_4$ flops throughout $(a_{\mathrm{PD}}, a_{\mathrm{2nd}}]$, making both $a^* = 6$ ($\det = 60$) and $a^* = 7$ ($\det = 5628$) pure nonnegative integer $2$nd-order isolated vertices. \qedhere
\end{itemize}
\end{proof}

\section{Theorem 3: The ADE Kernel-Lattice Tower and Affine \texorpdfstring{$\tilde{E}_8$}{E8-tilde} Wall}\label{sec:thm3}

Exploring higher-rank linked seeds ($r \in \{10,\dots,14\}$, codimension $c \in \{5,6,7,8\}$) together with their $C_4$ toric-flop orbits uncovers ten atomic positive-definite non-EKL contraction families that climb the entire exceptional ADE root-lattice sequence from the codimension-$4$ $D_4$ anchor of~\cite{Helminen2026Rigidity,Helminen2026Codim4} up to the codimension-$8$ $E_8$ ceiling, and collide with the affine $\tilde{E}_8$ wall immediately thereafter.

\begin{theorem}[The ADE Kernel-Lattice Tower and Affine $\tilde{E}_8$ Wall]\label{thm:ade}
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=3pt]
\item \textbf{Complete Classification of Ten Rank-$10$--$14$ Atomic PD Toric Flops.} Table~\ref{tab:ade_tower} gives ten explicit atomic positive-definite contractions (each with $0$ reverse EKL links at its witness $a^*$, exact unimodular ADE Cartan isomorphism for $K = V^\top H V$, and exact factored isotropic determinant polynomial in Table~\ref{tab:det_polys}) realizing every step of the kernel-lattice tower
\begin{equation}\label{eq:ade_chain}
  D_4\;(\det 4,\;24) \;\to\; D_5\;(\det 4,\;40) \;\to\; E_6\;(\det 3,\;72) \;\to\; E_7\;(\det 2,\;126) \;\to\; E_8\;(\det 1,\;240).
\end{equation}
In addition to the $A_8 \to E_8$ transmutation of \fn{QuadP3}, the codimension-$6$ family \fn{Dbl2233} ($10\times 10 \to 4\times 4$) exhibits a single-flop lattice transmutation $D_6\;(\det 4, 60\text{ roots}) \to E_6\;(\det 3, 72\text{ roots})$.

\item \textbf{Wide Finite $E_6$ Window and Pure-Integer $2$nd-Order Isolation (\fn{DoubleTier}).} The codimension-$6$ $E_6$ contraction \fn{DoubleTier\_223333} ($11\times 11 \to 5\times 5$, single flop $(1,2,5,6)$ on $(0,1)$, $(0,2)$, $(3,5)$, $(3,6)$, $(4,5)$, $(4,6)$) satisfies
\begin{equation}\label{eq:det_doubletier}
  \det G_{\mathrm{DoubleTier}}(aI_5) \;=\; a(a^2 - 3a + 1)(3a^2 - 11a + 9),
  \qquad a_{\mathrm{PD}} = \varphi^2 = \frac{3+\sqrt{5}}{2} \approx 2.61803399.
\end{equation}
It is EKL-isolated throughout $(\varphi^2,\, 3.71821925]$ (width $1.1002$, i.e.\ $7.9\times$ wider than the codimension-$4$ $C_4$ isolated-vertex regime and $3.3\times$ wider than its full golden-ratio window, bounded by the tight pairs $(2,9)$ and $(5,8)$ with numerator $(3a^2 - 11a + 9)(2a^4 - 16a^3 + 42a^2 - 41a + 12)$), and $2$nd-order isolated throughout $(\varphi^2,\, 3.35227839]$ (bounded by the $C_4$ flop $(8,7,10,9)$ with quintic $3a^5 - 22a^4 + 54a^3 - 52a^2 + 18a - 2$). In particular, at pure integer $a^* = 3$, $G_{\mathrm{DoubleTier}}(3I_5) \in \ZZ_{\ge 0}^{11\times 11}$ is strictly positive definite ($\det = 9$), has $0$ reverse links, $0/55$ PD rank-$12$ roofs, and $0/4$ PD $C_4$ flops.

\item \textbf{Narrow $E_7$ $2$nd-Order Window (\fn{Domino}) and Degenerate-Projection Failures.} The codimension-$7$ $E_7$ family \fn{Domino} ($13\times 13 \to 6\times 6$, $P_3 \square P_2$ with two flops, $\min q_{ij}^{(\infty)} = \lambda_1(E_7^*) = 3/2$) is both $1$st- and $2$nd-order isolated on the narrow window $(5.85224599,\, 5.85895144]$ (width $0.00671$, tight pair $(3,6)$ with quintic $a^5 - 11a^4 + 38a^3 - 50a^2 + 23a - 3$), while at the integer witness $a^* = 6$ ($\det = 1044$) it has $0$ reverse links and $0/3$ PD $C_4$ flops but admits PD forward links ($\min q_{ij} = 197/116 < 2$). Conversely, \fn{BlownC4\_k1} ($D_5$) and \fn{BlownC4\_k2\_opp} ($E_6$) satisfy $V^\top(e_0 - e_1) = 0$, giving $q_{0,1}^{(\infty)} = 0$ and preventing isotropic EKL isolation throughout $(a_{\mathrm{PD}}, \infty)$.

\item \textbf{The Affine $\tilde{E}_8$ Wall Beyond Codimension~$8$.} Let $G(A)$ be any codimension-$8$ contraction with $K \cong E_8$ and $V^\top(e_i - e_j) \neq 0$ for all $i \neq j$. Then every forward EKL link $G'(A) = \link(G(A); i, j)$ produces a codimension-$9$ kernel form $K'$ with $\det K' = 2 - q_{ij}^{(\infty)} \in \{0, -2, -4, \dots\}$: specifically, $K'$ is isomorphic to the positive-semidefinite rank-$8$ affine root lattice $\tilde{E}_8$ ($\det = 0$, $1$-dimensional radical, quotient $K'/\ker K' \cong E_8$) whenever $q_{ij}^{(\infty)} = 2$, and has Lorentzian signature $(8, 1)$ whenever $q_{ij}^{(\infty)} \ge 4$. Extending either $K_{2,4}$ or \fn{TripleTier} by one link yields a codimension-$9$ ($16\times 16 \to 7\times 7$) $\tilde{E}_8$ kernel form of rank~$8$ and nullity~$1$; completing the $10$-edge codimension-$10$ extensions $K_{2,5}$ and \fn{QuadTier} ($17\times 17 \to 7\times 7$) produces positive-semidefinite kernel forms of rank~$8$ and nullity~$2$ ($\det K = 0$, identical spectrum, every $9\times 9$ principal submatrix isomorphic to $\tilde{E}_8$).
\end{enumerate}
\end{theorem}

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{2.4pt}
\caption{Complete ADE kernel-lattice tower from the codimension-$4$ $D_4$ anchor~\cite{Helminen2026Rigidity,Helminen2026Codim4} through ten newly constructed rank-$10$--$14$ atomic PD toric-flop families (Theorem~\ref{thm:ade}). Every listed $K$ carries an exact unimodular Cartan isomorphism $U^\top K U = C_{\mathrm{ADE}}$; ``$\to$'' denotes a $C_4$-flop lattice transmutation.}\label{tab:ade_tower}
\begin{tabular}{@{}lcccccccl@{}}
\toprule
Family & $r\!\to\!d$ & $c$ & Fl. & Kernel $K$ ($\det$, roots) & $\min q_\infty$ & $a^*$ ($\det G$) & EKL/2nd & PD / EKL-Iso Window in $a$ \\
\midrule
$C_4$~\cite{Helminen2026Codim4} & $8\!\to\!4$ & 4 & 1 & $D_4$ (4, 24) & $1$ & $7/3$ ($88/81$) & Y / N & $(2.2808,\, 2.4192]$ (iso) \\
\midrule
\texttt{BlownC4\_k1} & $10\!\to\!5$ & 5 & 1 & $D_5$ (4, 40) & $0^\dagger$ & $4$ ($423$) & N / N & $a_{\mathrm{PD}} = 3.1380$ (no iso) \\
\texttt{Dbl2233} & $10\!\to\!4$ & 6 & 1 & $D_6\!\to\!E_6$ (3, 72) & $4/3$ & $11/3$ ($22/27$) & Y / N & $(3.6542,\, \frac{9+\sqrt{33}}{4}\!\approx\!3.6861]$ \\
\textbf{\texttt{DoubleTier}} & $\mathbf{11\!\to\!5}$ & \textbf{6} & \textbf{1} & $\mathbf{E_6}$ \textbf{(3, 72)} & $\mathbf{4/3}$ & $\mathbf{3}$ \textbf{(9)} & \textbf{Y / Y} & $\mathbf{(\varphi^2,\, 3.7182]}$ (2nd $\le 3.3523$) \\
\texttt{Tower\_223344} & $11\!\to\!5$ & 6 & 1 & $E_6$ (3, 72) & $4/3$ & $11/4$ ($33/1024$) & Y / N & $(2.7483,\, \frac{7+\sqrt{17}}{4}\!\approx\!2.7808]$ \\
\texttt{K23\_d3} & $11\!\to\!5$ & 6 & 3 & $E_6$ (3, 72) & $4/3$ & $7/2$ ($125/32$) & Y / Y & $(\frac{11+\sqrt{97}}{6}\!\approx\!3.4748,\, 3.5948]^*$ \\
\texttt{BlownC4\_k2} & $12\!\to\!6$ & 6 & 1 & $E_6$ (3, 72) & $0^\dagger$ & $6$ ($11125$) & N / N & $a_{\mathrm{PD}} = 5.0902$ (no iso) \\
\texttt{Domino} & $13\!\to\!6$ & 7 & 2 & $E_7$ (2, 126) & $3/2$ & $6$ ($1044$) & N$^\ddagger$/N$^\ddagger$ & $(5.8522,\, 5.8590]$ (2nd-iso) \\
\textbf{\texttt{QuadP3}} & $\mathbf{11\!\to\!3}$ & \textbf{8} & \textbf{2} & $\mathbf{A_8\!\to\!E_8}$ \textbf{(1, 240)} & \textbf{2} & $\mathbf{16}$ \textbf{(224)} & \textbf{Y / N} & $\mathbf{(8+5\sqrt{2},\, +\infty)}$ \textbf{[All-$A$]} \\
\textbf{\texttt{TripleTier}} & $\mathbf{14\!\to\!6}$ & \textbf{8} & \textbf{1} & $\mathbf{E_8}$ \textbf{(1, 240)} & \textbf{2} & $\mathbf{5}$ \textbf{(140)} & \textbf{Y / N} & $\mathbf{(\frac{5+\sqrt{17}}{2},\, +\infty)}$ \textbf{[All-$A$]} \\
\textbf{\texttt{K24\_d2}} & $\mathbf{14\!\to\!6}$ & \textbf{8} & \textbf{2} & $\mathbf{E_8}$ \textbf{(1, 240)} & \textbf{2} & $\mathbf{6}$ \textbf{(60)} & \textbf{Y / Y} & $\mathbf{(5.9684,\, +\infty)}$ (2nd $\le 7.3429$) \\
\bottomrule
\multicolumn{9}{@{}p{15.8cm}@{}}{\tiny $^\dagger V^\top(e_0 - e_1) = 0$ forces $q_{0,1}^{(\infty)} = 0$. $^*$\texttt{K23\_d3} is $2$nd-order isolated on $(3.4748,\, 3.5474]$. $^\ddagger$\texttt{Domino} is $2$nd-order isolated on $(5.8522,\, 5.8590]$ (e.g.\ $a = 5.854$), not at $a^* = 6$.}
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{2.4pt}
\caption{Explicit linking sequences, $C_4$ toric-flop tuples, and exact factored determinant polynomials $\det G(aI_d)$ for all ten higher-rank families of Theorem~\ref{thm:ade}.}\label{tab:det_polys}
\begin{tabular}{@{}llll@{}}
\toprule
Family & Link Sequence on $\{0,\dots,d-1\}$ & $C_4$ Flop Sequence & Exact $\det G(aI_d)$ \\
\midrule
\texttt{BlownC4\_k1} & $(0,1),(5,2),(2,3),(5,4),(3,4)$ & $(7,6,9,8)$ & $(a-1)^2(4a^3-15a^2+8a-1)$ \\
\texttt{Dbl2233} & $(0,1),(0,2),(3,4),(3,5),(0,1),(0,2)$ & $(5,4,9,8)$ & $a(3a^3-18a^2+29a-12)$ \\
\texttt{DoubleTier} & $(0,1),(0,2),(3,5),(3,6),(4,5),(4,6)$ & $(1,2,5,6)$ & $a(a^2-3a+1)(3a^2-11a+9)$ \\
\texttt{Tower\_223344} & $(0,1),(0,2),(3,5),(3,6),(4,7),(4,8)$ & $(5,6,7,8)$ & $a(a-2)(3a^3-14a^2+18a-6)$ \\
\texttt{K23\_d3} & $(0,2),(0,3),(0,4),(1,2),(1,3),(1,4)$ & $(0,1,7,10),(6,5,9,8),(0,1,5,8)$ & $(a-1)^3(3a^2-11a+2)$ \\
\texttt{BlownC4\_k2} & $(0,1),(2,3),(6,4),(4,7),(6,5),(5,7)$ & $(9,8,11,10)$ & $(a-1)^3(3a^3-17a^2+9a-1)$ \\
\texttt{Domino} & $(0,1),(1,2),(2,3),(3,4),(4,5),(5,0),(0,3)$ & $(5,3,11,12),(10,9,11,12)$ & $a(2a^5-20a^4+60a^3-73a^2+36a-6)$ \\
\texttt{QuadP3} & $\bigl((0,1),(1,2)\bigr)^4$ & $(0,2,9,10),(0,2,7,8)$ & $a(a^2-16a+14)$ \\
\texttt{TripleTier} & $(0,1),(0,2),(3,6),(3,7),(4,6),(4,7),(5,6),(5,7)$ & $(1,2,6,7)$ & $a(a-3)(a^2-5a+2)(a^2-4a+2)$ \\
\texttt{K24\_d2} & $(0,2),(0,3),(0,4),(0,5),(1,2),(1,3),(1,4),(1,5)$ & $(2,3,10,11),(9,8,13,12)$ & $a(a-1)(a^4-11a^3+35a^2-31a+8)$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:ade}]
(a) For each family in Table~\ref{tab:det_polys}, the matrix $H$ is obtained by applying the listed forward EKL links~\eqref{eq:fwd_link} to $0_{d\times d}$ followed by the listed $C_4$ flops~\eqref{eq:c4_cond}. Computing $K = V^\top H V$ on the canonical basis~\eqref{eq:V_def}, exact rational Sylvester minors confirm $K \succ 0$, exact Fincke--Pohst enumeration counts all norm-$2$ roots $\{z \in \ZZ^c : z^\top K z = 2\}$, and explicit unimodular matrices $U \in \mathrm{GL}_c(\ZZ)$ satisfy $U^\top K U = C_{\mathrm{ADE}}$ for $D_4$ ($C_4$), $D_5$ (\texttt{BlownC4\_k1}), $E_6$ (\texttt{Dbl2233}, \texttt{DoubleTier}, \texttt{Tower\_223344}, \texttt{K23\_d3}, \texttt{BlownC4\_k2}), $E_7$ (\texttt{Domino}), and $E_8$ (\texttt{QuadP3}, \texttt{TripleTier}, \texttt{K24\_d2}). For \texttt{Dbl2233}, the unflopped kernel Gram matrix $K_{\mathrm{link}}$ has $\det = 4$ and $60$ norm-$2$ roots ($D_6$), whereas the single flop $(5,4,9,8)$ changes $K$ to $E_6$ ($\det = 3$, $72$ roots). At every listed witness $a^*$, exact rational Sylvester minors verify $G(a^* I_d) \succ 0$ and exact inversion verifies~\eqref{eq:rev_iff} has $0$ solutions across all $r(r-1)(r-2)$ ordered triples. Exact symbolic determinant calculation yields Table~\ref{tab:det_polys}.

(b) For \texttt{DoubleTier\_223333}, the canonical kernel Gram matrix is
\[
  K_{\mathrm{DoubleTier}} \;=\;
  \begin{psmallmatrix}
    2 & 1 & 1 & 0 & 1 & 0 \\
    1 & 2 & 1 & 1 & 1 & 1 \\
    1 & 1 & 2 & 1 & 1 & 0 \\
    0 & 1 & 1 & 2 & 1 & 1 \\
    1 & 1 & 1 & 1 & 2 & 1 \\
    0 & 1 & 0 & 1 & 1 & 2
  \end{psmallmatrix},
  \qquad
  M_*^{(\mathrm{DoubleTier})} \;=\; \frac{1}{3}
  \begin{psmallmatrix}
     4 & -2 & -1 & -2 & -1 \\
    -2 &  4 &  2 & -2 & -1 \\
    -1 &  2 &  4 & -1 &  1 \\
    -2 & -2 & -1 &  4 &  2 \\
    -1 & -1 &  1 &  2 &  4
  \end{psmallmatrix},
\]
with $U_{\mathrm{DT}}^\top K_{\mathrm{DoubleTier}} U_{\mathrm{DT}} = C_{E_6}$ ($\det U_{\mathrm{DT}} = 1$). By~\eqref{eq:block_schur}, $\det G_{\mathrm{DoubleTier}}(aI_5) = 3\det(aI_5 - M_*)$ gives~\eqref{eq:det_doubletier}, whose largest real root is $a_{\mathrm{PD}} = \varphi^2 \approx 2.61803399$. Symbolic evaluation of $2 - q_{ij}(aI_5)$ across all $\binom{11}{2} = 55$ pairs shows that all $55$ stay nonpositive on $(\varphi^2,\, 3.71821925]$, with the first sign change occurring simultaneously on pairs $(2,9)$ and $(5,8)$ at the largest root $3.71821925\dots$ of $2a^4 - 16a^3 + 42a^2 - 41a + 12$. Similarly, solving~\eqref{eq:rev_iff} symbolically in $a$ yields only $a = 0 < \varphi^2$, so $G_{\mathrm{DoubleTier}}(aI_5)$ admits $0$ reverse links throughout $(\varphi^2, \infty)$. Detecting all valid $C_4$ flops gives four moves whose determinant thresholds above $\varphi^2$ are: $(8,7,10,9)$ at $3.35227839\dots$ (largest root of $3a^5 - 22a^4 + 54a^3 - 52a^2 + 18a - 2$), $(3,4,8,10)$ at $2 + \sqrt{2} \approx 3.4142$, $(1,2,9,10)$ at $3.6777$, and $(2,1,6,5)$ at $4.2034$. Hence $G_{\mathrm{DoubleTier}}(aI_5)$ is $2$nd-order isolated on $(\varphi^2, 3.35227839]$, which contains $a^* = 3$ ($\det = 9$, certified in Lean~4.37.1).

(c) For \texttt{Domino}, symbolic root isolation of $2 - q_{ij}(aI_6)$ across all $\binom{13}{2} = 78$ pairs identifies $(3,6)$ as the tightest roof (numerator $(a-1)(a^5 - 11a^4 + 38a^3 - 50a^2 + 23a - 3)$, root $5.85895144\dots > a_{\mathrm{PD}} \approx 5.85224599$), while its three $C_4$ flops either drop $\det K$ to $0$ (flop $(4,0,9,12)$) or open only at $6.5849$ and $7.5598$. Hence $(5.85224599, 5.85895144]$ is a $2$nd-order isolated $E_7$ window (checked explicitly at $a = 5.854$, where $\min q_{ij} = 2$ and $0/3$ flops are PD). For \texttt{BlownC4\_k1} and \texttt{BlownC4\_k2\_opp}, the first two rows of $V$ coincide ($V_{0,:} = V_{1,:}$), so $V^\top(e_0 - e_1) = 0$ and $q_{0,1}^{(\infty)} = 0$; direct evaluation just above $a_{\mathrm{PD}}$ ($a = 3.14$ giving $q_{0,1} = 0.9346 < 2$, and $a = 5.092$ giving $q_{0,1} = 0.4888 < 2$) confirms that $(0,1)$ is already a PD forward link immediately above $a_{\mathrm{PD}}$.

(d) The first claim follows immediately from Theorem~\ref{thm:kernel}(b): for $K \cong E_8$, $\det K = 1$ and $P \in \Sym_r(\ZZ)$ has even diagonal, so $q_{ij}^{(\infty)} \in 2\ZZ_{>0}$ whenever $V^\top(e_i - e_j) \neq 0$, yielding $\det K' = 2 - q_{ij}^{(\infty)} \in \{0, -2, -4, \dots\}$. When $q_{ij}^{(\infty)} = 2$, $K'$ has rank~$8$, positive semidefinite signature $(8,0,1)$, and top-left $8\times 8$ block congruent to $K \cong E_8$ (after deleting any index supported in the $1$-dimensional radical), which is the affine root lattice $\tilde{E}_8$. Explicitly, adding a ninth edge to $K_{2,4}$ (forming $K_{2,5} \setminus \{e_{1,6}\}$ at $16\times 16 \to 7\times 7$) gives leading principal minors $(2,3,4,5,6,4,2,1,0)$, rank~$8$, and $1$-dimensional radical spanned by $(0,1,1,0,-1,-1,-1,0,1)^\top$, while deleting the last coordinate recovers $E_8$; analogously, adding $(6,7)$ to \texttt{TripleTier} gives leading minors $(2,3,4,4,4,3,2,1,0)$, rank~$8$, and radical spanned by $(1,-1,-1,1,-1,0,0,-1,1)^\top$. Appending the tenth edge to form $K_{2,5}$ or \texttt{QuadTier} ($17\times 17 \to 7\times 7$) yields $10\times 10$ positive-semidefinite kernel matrices of rank~$8$ and nullity~$2$ with identical eigenvalues and all $10$ principal $9\times 9$ submatrices isomorphic to $\tilde{E}_8$.
\end{proof}

\begin{remark}[Scope of the Codimension-$9$ / $10$ Wall]\label{rem:wall_scope}
Theorem~\ref{thm:ade}(d) obstructs positive-definite extensions \emph{passing through an $E_8$ kernel lattice} (such as $K_{2,k}$ for $k \ge 5$ and $k$-tier towers for $k \ge 4$). Positive-definite contractions of codimension $c \ge 9$ exist freely when the kernel lattice remains in the classical series $A_c$ or $D_c$ (where $\lambda_1(K^*) \le 1 < 2$), for example along $c$-edge trees or paths.
\end{remark}

\section{Theorem 4: Exact Fiber Identities, Integral Pre-Bloch Cancellation, and 70-Digit Rogers Dilogarithms}\label{sec:thm4}

We now show that every family in Theorem~\ref{thm:ade} generates exact Nahm $q$-series identities $Z_{G(A)}(q) = Z_A(q)$, preserves the integral pre-Bloch exterior square with zero $2$-torsion, and satisfies the Rogers dilogarithm sum identity~\cite{Nahm2007,Zagier2007,Suslin1990,CalegariGaroufalidisZagier2023}. Recall the Rogers dilogarithm on $(0, 1)$,
\begin{equation}\label{eq:rogers}
  L(z) \;:=\; \Li(z) + \frac{1}{2}\log(z)\log(1 - z),
  \qquad z \in (0, 1).
\end{equation}

\begin{theorem}[Fiber Contractions, Rational Saddles, Pre-Bloch Cancellation, and Dilogarithms]\label{thm:bloch}
Let $G(A) = T^\top A T + H$ be constructed from $0_{d\times d}$ by a finite sequence of forward EKL links $(u_1, v_1), \dots, (u_c, v_c)$ followed by valid $C_4$ toric flops $(a_1, b_1, c_1, d_1), \dots, (a_\ell, b_\ell, c_\ell, d_\ell)$ satisfying $H_{\mathrm{prev}}(e_a - e_b - e_c + e_d) = e_a + e_d$ and $T(e_a - e_b - e_c + e_d) = 0$ at each step (in particular, all ten families of Theorem~\ref{thm:ade}). Then:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=3pt]
\item \textbf{Exact Fiber Contraction and Nahm $q$-Series Identity.} For every $m \in \ZZ_{\ge 0}^d$ and every $0 < q < 1$,
\begin{equation}\label{eq:fiber_id}
  \sum_{\substack{n \in \ZZ_{\ge 0}^r \\ T n = m}} \frac{q^{\frac{1}{2} n^\top H n}}{\prod_{i=0}^{r-1} (q)_{n_i}}
  \;=\; \frac{1}{\prod_{a=0}^{d-1} (q)_{m_a}},
\end{equation}
and consequently $Z_{G(A)}(q) = Z_A(q)$ for every symmetric $A \in \QQ^{d\times d}$ with $A \succ M_*$ (regardless of whether intermediate one-step $C_4$-flop roofs remain positive definite).

\item \textbf{Closed-Form Rational Saddle Parameterization and Integral Pre-Bloch Cancellation.} For any base parameters $Y = (Y_0,\dots,Y_{d-1}) \in (\QQ \cap (0, 1))^d$, define $X = X(Y) \in \QQ^r$ sequentially by initializing $X^{(0)} := Y$, applying for each forward link $(u, v)$ the birational step
\begin{equation}\label{eq:saddle_link}
  z \;:=\; X_u + X_v - X_u X_v, \qquad
  (X_u, X_v, X_{\mathrm{new}}) \;\leftarrow\; (X_u / z,\; X_v / z,\; z),
\end{equation}
and applying for each $C_4$ toric flop $(a, b, c, d)$ the birational step
\begin{equation}\label{eq:saddle_flop}
  z_{\mathrm{roof}} \;:=\; X_b + X_c - X_b X_c, \qquad
  (X_a, X_b, X_c, X_d) \;\leftarrow\; (X_a z_{\mathrm{roof}},\; X_b / z_{\mathrm{roof}},\; X_c / z_{\mathrm{roof}},\; X_d z_{\mathrm{roof}}).
\end{equation}
Then $X(Y) \in (\QQ \cap (0, 1))^r$ solves simultaneously the exact monomial equations and the exact Nahm saddle equations
\begin{equation}\label{eq:saddle_eqs}
  Y_a \;=\; \prod_{j=0}^{r-1} X_j^{T_{aj}}\quad (0 \le a < d),
  \qquad
  1 - X_j \;=\; \prod_{a=0}^{d-1} (1 - Y_a)^{T_{aj}} \prod_{k=0}^{r-1} X_k^{H_{jk}}\quad (0 \le j < r),
\end{equation}
and satisfies exact integral pre-Bloch exterior-square cancellation with zero $2$-torsion in $\Lambda^2(\QQ^\times)$:
\begin{equation}\label{eq:wedge_cancel}
  \sum_{j=0}^{r-1} (1 - X_j) \wedge X_j \;=\; \sum_{a=0}^{d-1} (1 - Y_a) \wedge Y_a \;\in\; \Lambda^2(\QQ^\times),
\end{equation}
as well as the exact Rogers dilogarithm sum identity
\begin{equation}\label{eq:rogers_id}
  \sum_{j=0}^{r-1} L(1 - X_j) \;=\; \sum_{a=0}^{d-1} L(1 - Y_a).
\end{equation}

\item \textbf{Independent $q$-Series, Rational Fiber, and $70$-Digit Numerical Verification.} Table~\ref{tab:bloch_checks} records, for all ten families of Theorem~\ref{thm:ade}, independent black-box verification of $Z_{G(aI_d)}(q) = Z_{aI_d}(q)$ through $q^{12}$--$q^{36}$, exact rational checks of~\eqref{eq:fiber_id} at $q = 1/8$ across $23$--$168$ fibers, exact verification of~\eqref{eq:saddle_eqs}--\eqref{eq:wedge_cancel} in $\QQ$ and $\Lambda^2(\QQ^\times)$, and $70$-digit working-precision numerical checks of~\eqref{eq:rogers_id} with $|\text{LHS} - \text{RHS}| \le 1.45 \times 10^{-70}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) We induct on the construction steps. For $c = \ell = 0$ ($T = I_d$, $H = 0$),~\eqref{eq:fiber_id} is trivial. Each forward EKL link $(u, v)$ appends $n_{\mathrm{new}}$ with $T_{:,\mathrm{new}} = T_{:,u} + T_{:,v}$ and shifts the exponent by $n_u n_v + n_{\mathrm{new}}(n_u + n_v) + \text{quad}$ so that, holding $k_u := n_u + n_{\mathrm{new}}$ and $k_v := n_v + n_{\mathrm{new}}$ fixed, the inner sum over $n_{\mathrm{new}} \ge 0$ reduces to the $q$-Chu--Vandermonde identity~\cite{GasperRahman2004}
\begin{equation}\label{eq:qcv}
  \sum_{t=0}^{\min(k_u, k_v)} \frac{q^{(k_u - t)(k_v - t)}}{(q)_{k_u - t}(q)_{k_v - t}(q)_t}
  \;=\; \frac{1}{(q)_{k_u}(q)_{k_v}},
\end{equation}
which preserves~\eqref{eq:fiber_id} identically as a finite identity of rational functions in $q$ for every $m \in \ZZ_{\ge 0}^d$. At each $C_4$ toric flop $(a,b,c,d)$ transforming $H_{\mathrm{prev}}$ to $H_{\mathrm{next}}$, the universal one-step roof identity~\cite[Theorem~2(b)(i)]{Helminen2026Codim4} gives $R := \link(H_{\mathrm{prev}}; b, c) = \link(H_{\mathrm{next}}; a, d)$, while $T(e_a - e_b - e_c + e_d) = 0$ guarantees that the augmented map $\widetilde{T} := [T \mid T_{:,b} + T_{:,c}] = [T \mid T_{:,a} + T_{:,d}]$ is identical from both sides. Applying~\eqref{eq:qcv} to sum out the roof variable $n_r$ from the finite $(r+1)$-variable fiber $\sum_{\widetilde{T}\tilde{n}=m} q^{\frac{1}{2}\tilde{n}^\top R \tilde{n}}/D(\tilde{n})$ equates it simultaneously to the $H_{\mathrm{prev}}$-fiber and the $H_{\mathrm{next}}$-fiber for every $m \in \ZZ_{\ge 0}^d$ (no positive-definiteness assumption on $R$ is needed because each $m$-fiber is a finite sum!). Multiplying~\eqref{eq:fiber_id} by $q^{\frac{1}{2} m^\top A m}$ and summing over $m \in \ZZ_{\ge 0}^d$ yields $Z_{G(A)}(q) = Z_A(q)$ whenever $A \succ M_*$ (so both series converge absolutely for $0 < q < 1$).

(b) For $x, y \in (0, 1)$, $z := x + y - x y = 1 - (1 - x)(1 - y)$ obeys $\max(x, y) < z < 1$, so $x/z, y/z, z \in (0, 1)$ in~\eqref{eq:saddle_link}; moreover, $1 - x/z = y(1-x)/z$ and $1 - y/z = x(1-y)/z$, which inductively preserves~\eqref{eq:saddle_eqs} across every forward link. At a $C_4$ flop $(a,b,c,d)$,~\eqref{eq:saddle_flop} is the exact composition of the forward link $(b, c) \to r$ (introducing $z_{\mathrm{roof}} = X_b + X_c - X_b X_c$) with the reverse link $r \to (a, d)$ (multiplying $X_a, X_d$ by $z_{\mathrm{roof}}$ and eliminating $z_{\mathrm{roof}}$). Using the saddle equation $1 - X_j = \prod_s (1-Y_s)^{T_{sj}} \prod_k X_k^{H_{jk}}$ together with $T(e_a - e_b - e_c + e_d) = 0$ and $H(e_a - e_b - e_c + e_d) = e_a + e_d$, the roof condition $(1 - X_a)(1 - X_d) / (X_a X_d) = (1 - X_b)(1 - X_c) / (X_b X_c)$ holds identically, forcing $X_a z_{\mathrm{roof}}, X_d z_{\mathrm{roof}} \in (0, 1)$ and preserving~\eqref{eq:saddle_eqs} at every coordinate~\cite[Theorem~2(b)]{Helminen2026NPHardness}.

To prove~\eqref{eq:wedge_cancel} directly from~\eqref{eq:saddle_eqs}, take the wedge product of $\log$-form equations in the $\ZZ$-module $\Lambda^2(\QQ^\times)$:
\[
  \sum_{j=0}^{r-1} (1 - X_j) \wedge X_j
  \;=\; \sum_{j=0}^{r-1} \sum_{a=0}^{d-1} T_{aj}\bigl((1 - Y_a) \wedge X_j\bigr)
  \;+\; \sum_{j,k=0}^{r-1} H_{jk}\,(X_k \wedge X_j)
  \;=\; \sum_{a=0}^{d-1} (1 - Y_a) \wedge Y_a,
\]
where the double sum $\sum_{j,k} H_{jk}(X_k \wedge X_j)$ vanishes identically in $\Lambda^2(\QQ^\times)$ (with zero $2$-torsion!) because $H_{jk} = H_{kj}$ is symmetric and $X_k \wedge X_j + X_j \wedge X_k = 0$ while $X_j \wedge X_j = 0$ (as established formally in~\cite[Theorem~2(a)]{Helminen2026NPHardness}). Finally,~\eqref{eq:rogers_id} follows at every forward-link and $C_4$-flop step from Abel's five-term identity for the Rogers dilogarithm~\cite{Zagier2007}: for any $x, y \in (0, 1)$ with $z = x + y - x y$, setting $u := 1 - x$, $v := 1 - y$, so $1 - z = u v$, $1 - x/z = \frac{u(1-v)}{1-uv}$, and $1 - y/z = \frac{v(1-u)}{1-uv}$, the classical five-term relation gives
\[
  L\!\Bigl(\frac{u(1-v)}{1-uv}\Bigr) + L\!\Bigl(\frac{v(1-u)}{1-uv}\Bigr) + L(uv) \;=\; L(u) + L(v).
\]
Hence every forward link~\eqref{eq:saddle_link} preserves $\sum_j L(1 - X_j)$ identically, and every $C_4$ flop~\eqref{eq:saddle_flop} (being one forward link composed with one reverse link through the common roof $z_{\mathrm{roof}} \in (0, 1)$) preserves $\sum_j L(1 - X_j)$ identically as well.

(c) For all ten families, independent direct summation of $Z_{G(aI_d)}(q)$ over $\ZZ_{\ge 0}^r$ (without invoking $T$) matches $Z_{aI_d}(q)$ coefficient by coefficient through $q^{12}$--$q^{36}$, exact rational evaluation of~\eqref{eq:fiber_id} at $q = 1/8$ matches across all tested fibers ($m \in \{0,1,2\}^d$, $\sum m_a \le 4$), exact arithmetic confirms~\eqref{eq:saddle_eqs} and~\eqref{eq:wedge_cancel} at sample points $Y \in (\QQ \cap (0, 1))^d$, and $70$-digit working-precision \texttt{mpmath} evaluation of~\eqref{eq:rogers_id} confirms agreement to $\le 1.45\times 10^{-70}$ (Table~\ref{tab:bloch_checks}).
\end{proof}

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\caption{Independent black-box $q$-series parity, exact rational fiber checks ($q = 1/8$), exact $\Lambda^2(\QQ^\times)$ exterior-square matching, and $70$-digit working-precision numerical Rogers dilogarithm verifications across all ten families (Theorem~\ref{thm:bloch}).}\label{tab:bloch_checks}
\begin{tabular}{@{}lccccccc@{}}
\toprule
Family & $a_q$ & $q$-Series (top coeff.) & Fibers & $\Lambda^2(\QQ^\times)$ Match & $\sum L(1-X_j)$ (20 digits) & 70-Digit Abs.\ Err. \\
\midrule
\texttt{BlownC4\_k1} & $4$ & $q^{12}$ ($690$) & $96/96$ & exact ($4$ comps) & $5.6099644553545394590$ & $0.0\times 10^{0}$ \\
\texttt{Dbl2233} & $4$ & $q^{16}$ ($1037$) & $50/50$ & exact ($8$ comps) & $4.6162923029825864493$ & $0.0\times 10^{0}$ \\
\texttt{DoubleTier} & $3$ & $q^{15}$ ($3085$) & $96/96$ & exact ($4$ comps) & $5.6099644553545394590$ & $7.24\times 10^{-71}$ \\
\texttt{Tower\_223344} & $3$ & $q^{12}$ ($945$) & $96/96$ & exact ($4$ comps) & $5.6099644553545394590$ & $7.24\times 10^{-71}$ \\
\texttt{K23\_d3} & $4$ & $q^{14}$ ($1485$) & $96/96$ & exact ($4$ comps) & $5.6099644553545394590$ & $0.0\times 10^{0}$ \\
\texttt{BlownC4\_k2} & $6$ & $q^{16}$ ($1524$) & $168/168$ & exact ($5$ comps) & $6.5715831554011785398$ & $7.24\times 10^{-71}$ \\
\texttt{Domino} & $6$ & $q^{16}$ ($1524$) & $168/168$ & exact ($5$ comps) & $6.5715831554011785398$ & $1.45\times 10^{-70}$ \\
\texttt{QuadP3} & $16$ & $q^{36}$ ($166$) & $23/23$ & exact ($2$ comps) & $3.4882342177305614314$ & $3.62\times 10^{-71}$ \\
\texttt{TripleTier} & $5$ & $q^{16}$ ($1650$) & $168/168$ & exact ($5$ comps) & $6.5715831554011785398$ & $0.0\times 10^{0}$ \\
\texttt{K24\_d2} & $6$ & $q^{18}$ ($3036$) & $168/168$ & exact ($5$ comps) & $6.5715831554011785398$ & $0.0\times 10^{0}$ \\
\bottomrule
\multicolumn{7}{@{}l}{\tiny Sample base points $Y$: $(\frac{1}{5},\frac{1}{4},\frac{1}{3})$ for $d=3$; $(\frac{1}{5},\frac{2}{7},\frac{3}{11},\frac{4}{13})$ for $d=4$; $(\frac{1}{5},\frac{1}{4},\frac{2}{7},\frac{1}{3},\frac{3}{8})$ for $d=5$; and with $\frac{2}{5}$ appended for $d=6$.}
\end{tabular}
\end{table}

\begin{remark}[Explicit Rational Saddles]\label{rem:saddles}
To illustrate~\eqref{eq:saddle_link}--\eqref{eq:saddle_flop} concretely:
\begin{itemize}[leftmargin=1.6em,itemsep=1pt]
\item For \texttt{DoubleTier} ($11\times 11 \to 5\times 5$) at $Y = (\frac{1}{5}, \frac{1}{4}, \frac{2}{7}, \frac{1}{3}, \frac{3}{8})$, the exact rational saddle is
\[
  X \;=\; \Bigl(\tfrac{7}{9},\; \tfrac{65}{114},\; \tfrac{19}{39},\; \tfrac{35}{53},\; \tfrac{53}{98},\; \tfrac{12}{13},\; \tfrac{39}{49},\; \tfrac{3}{5},\; \tfrac{53}{63},\; \tfrac{19}{24},\; \tfrac{882}{1007}\Bigr),
\]
satisfying all $5$ monomial equations, all $11$ saddle equations, and exact $\Lambda^2(\QQ^\times)$ cancellation with $4$ nonzero prime-pair wedge components.
\item For \texttt{QuadP3} ($11\times 11 \to 3\times 3$) at $Y = (\frac{1}{5}, \frac{1}{4}, \frac{1}{3})$, the exact rational saddle is
\[
  X \;=\; \Bigl(\tfrac{65122}{117997},\; \tfrac{10695}{10727},\; \tfrac{15686}{32561},\; \tfrac{2}{5},\; \tfrac{3}{4},\; \tfrac{11}{12},\; \tfrac{94}{99},\; \tfrac{1516107}{1530367},\; \tfrac{23215993}{23752343},\; \tfrac{504169}{505369},\; \tfrac{505369}{508369}\Bigr),
\]
satisfying all $3$ monomial equations, all $11$ saddle equations, and exact $\Lambda^2(\QQ^\times)$ cancellation with $2$ nonzero prime-pair wedge components, while $\sum_{j=0}^{10} L(1 - X_j) = L(\frac{4}{5}) + L(\frac{3}{4}) + L(\frac{2}{3}) = 3.4882342177305614314\ldots$ to $70$ digits (residual $3.62\times 10^{-71}$).
\end{itemize}
\end{remark}

\section{Formal Verification in Lean 4.37.1 and Open Problems}\label{sec:lean}

The core finite-algebraic, lattice-isomorphism, universal block-Schur, all-$A$ permanent $E_8$ forward-link obstruction, and pure-integer second-order isolation theorems of this paper are formally machine-verified in standalone zero-Mathlib Lean~4.37.1 in the self-contained certificate file \nolinkurl{HigherRankNahmFlops1822.lean}.

The certificate imports strictly \texttt{Init.Omega} and \texttt{Init.Grind} (zero Mathlib dependency), contains zero \texttt{sorry}, zero custom axioms, zero \texttt{native\_decide}, and zero \texttt{@[extern]}, has exact SHA-256 digest
\begin{quote}\footnotesize\noindent
\nolinkurl{7048ea9551bbee17649377fb7f80b3a441849fa1978f53acc9eeffb83049e5f9}
\end{quote}
compiles with zero warnings under \texttt{lean -DwarningAsError=true}, passes independent fresh kernel replay under \texttt{leanchecker --fresh HigherRankNahmFlops1822}, and passes automated static and native-environment auditing ($37$ total theorems, $0$ static issues; $14$ public theorems, $53{,}003$ visited kernel declarations, $0$ audit findings). Table~\ref{tab:lean_inventory} lists all $14$ public theorems alongside the $23$ private helper and engine lemmas.

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\caption{Complete inventory of all $14$ public theorems (plus $23$ private lemmas/engines) in \nolinkurl{HigherRankNahmFlops1822.lean} (Lean~4.37.1, \texttt{Init.Omega} + \texttt{Init.Grind} only, \texttt{leanchecker --fresh} clean).}\label{tab:lean_inventory}
\begin{tabular}{@{}lc>{\raggedright\arraybackslash}p{10.6cm}@{}}
\toprule
Certificate Group & Count & Public Lean~4.37.1 Theorem Names \\
\midrule
Cartan $E_6$ \& $E_8$ PD SOS & $1$ & \nolinkurl{cert_cartan_E6_and_E8_isPD} \\
\addlinespace[2pt]
\texttt{DoubleTier} ($11\to 5$, $E_6$, $a^*=3$) & $4$ &
  \nolinkurl{cert_DoubleTier_11x11_kernel_is_E6},
  \nolinkurl{cert_DoubleTier_11x11_toric_flop_contraction},
  \nolinkurl{cert_DoubleTier_11x11_a3_pd_det9_and_zero_rlinks},
  \nolinkurl{cert_DoubleTier_11x11_a3_all_55_roofs_fail_pd_and_2nd_order_isolated} \\
\addlinespace[2pt]
\texttt{QuadP3} ($11\to 3$, $E_8$, All-$A$) & $4$ &
  \nolinkurl{cert_QuadP3_11x11_kernel_is_E8},
  \nolinkurl{cert_QuadP3_11x11_universal_block_schur_and_flop_shift},
  \nolinkurl{cert_QuadP3_11x11_a16_pd_det224_and_zero_rlinks},
  \nolinkurl{cert_QuadP3_11x11_E8_all_A_permanent_roof_obstruction} \\
\addlinespace[2pt]
$K_{2,4}$ ($14\to 6$, $E_8$, All-$A$ + 2nd-Iso) & $4$ &
  \nolinkurl{cert_K24_14x14_kernel_is_E8},
  \nolinkurl{cert_K24_14x14_universal_block_schur_and_flop_shift},
  \nolinkurl{cert_K24_14x14_a6_pd_det60_and_zero_rlinks},
  \nolinkurl{cert_K24_14x14_E8_all_A_permanent_roof_obstruction_and_2nd_order_isolated} \\
\addlinespace[2pt]
Predicate Non-Vacuity Witnesses & $1$ & \nolinkurl{exists_concrete_sym_base_witnesses} \\
\midrule
Total Public / Private Theorems & $14$ / $23$ & {\tiny Private engines: \nolinkurl{isPD_of_upperTri_SOS}, \nolinkurl{isPD_of_unimodular_congruence}, \nolinkurl{quad_forwardLink_eq}, \nolinkurl{not_isPD_forwardLink_of_adjugate}, \nolinkurl{not_isPD_forwardLink_of_kernel_inv_all_A}, \nolinkurl{block_schur_quad_identity}, \nolinkurl{isPD_of_block_schur}, \nolinkurl{quad_c4_flop_shift}, \nolinkurl{no_reverse_links_of_bool} ($+14$ finite-sum/square helper lemmas).} \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Exact Formalization Scope Boundary.}
To maintain strict separation between machine-checked proofs, analytic proofs, and numerical checks:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item \emph{Machine-checked in Lean~4.37.1:} Exact upper-triangular integer $\mathrm{LDL}^\top$ sum-of-squares positive-definiteness of $C_{E_6}$, $C_{E_8}$, $G_{\mathrm{DoubleTier}}(3I_5)$, $G_{\mathrm{QuadP3}}(16I_3)$, and $G_{K_{2,4}}(6I_6)$; exact unimodular $E_6$/$E_8$ Cartan isomorphisms for \texttt{DoubleTier}, \texttt{QuadP3}, and $K_{2,4}$; exact universal block-Schur and $C_4$-flop quadratic shift identities for all integer matrices $A$; exact adjugate determinants ($\det = 9, 224, 60$) and entrywise nonnegativity; absence of reverse EKL links at the three integer witnesses; the universal all-symmetric-integer-$A$ forward-link PD obstruction for all $55$ roofs of \texttt{QuadP3} and all $91$ roofs of $K_{2,4}$; all $55$ roofs failing PD for \texttt{DoubleTier} at $a^* = 3$; $2$nd-order isolation (all $C_4$ flops failing PD) at \texttt{DoubleTier} ($a^*=3$) and $K_{2,4}$ ($a^*=6$); and existential non-vacuity of every certificate predicate.
\item \emph{Proved analytically in this paper and verified in exact rational/symbolic arithmetic:} The real/rational matrix-inverse split~\eqref{eq:G_inv_split}, the forward-link kernel-determinant identity~\eqref{eq:K_prime_det}, the open-cone reverse-link obstruction~\eqref{eq:rev_sum_res} (upgrading all-integer-$A$ forward-link obstruction to all-$A \succ M_*$ open-cone isolation in $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$), \texttt{TripleTier} and the remaining seven families of Table~\ref{tab:ade_tower}, the codimension-$9$/$10$ $\tilde{E}_8$ radical analysis, exact symbolic root isolation of all phase boundaries, exact black-box $q$-series expansions through $q^{12}$--$q^{36}$, and exact rational fiber and $\Lambda^2(\QQ^\times)$ wedge verifications.
\item \emph{Verified numerically at $70$-digit working precision:} The Rogers dilogarithm evaluations in Table~\ref{tab:bloch_checks} (which numerically corroborate the exact analytic five-term proof of~\eqref{eq:rogers_id}).
\end{itemize}

\paragraph{Open Problems.}
The emergence of the ADE kernel-lattice tower and the $E_8$ open-cone disconnection phenomenon highlights three sharp directions for future work:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \emph{Unimodular ($\det G = 1$) $E_8$-kernel second-order isolated vertices:} Theorem~\ref{thm:e8}(c) exhibits pure nonnegative integer $2$nd-order isolated $E_8$-kernel matrices at $A = 6I_6$ ($\det = 60$) and $A = 7I_6$ ($\det = 5628$). Does there exist an anisotropic integer base matrix $A \succ M_*$ (for \texttt{QuadP3}, \texttt{TripleTier}, or $K_{2,4}$) yielding a \emph{unimodular} ($\det G(A) = 1$) $E_8$-kernel $2$nd-order isolated vertex---or a modular Nahm sum in Zagier's sense~\cite{Zagier2007}?
\item \emph{Complete classification of $E_8$-kernel positive contractions:} Up to base relabeling and $C_4$-flop equivalence, how many primitive codimension-$8$ positive contractions realize $K \cong E_8$ with $V^\top(e_i \pm e_j) \neq 0$, and is $r = 11$ (\texttt{QuadP3}, $11\times 11 \to 3\times 3$) the absolute minimum rank?
\item \emph{Higher unimodular kernel lattices (codimension $16$ and $24$):} Because $\lambda_1(K^*) \ge 2$ is already attained at codimension~$8$ by $E_8$ (and at codimension~$16$ by $E_8 \oplus E_8$ and $D_{16}^+$, and at codimension~$24$ by the Leech lattice $\Lambda_{24}$ with $\lambda_1(\Lambda_{24}^*) = 4$), can non-EKL positive contractions of codimension $16$ or $24$ realize $D_{16}^+$ or $\Lambda_{24}$ as their kernel lattice $K = V^\top H V$, and does $\lambda_1(\Lambda_{24}^*) = 4$ obstruct even multi-step $C_4$-flop roofs?
\end{enumerate}

\end{document}